\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs,enumitem,microtype}
\usepackage[a4paper,textwidth=156mm,textheight=242mm,centering,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor,xurl,tikz,needspace}
\definecolor{inkblue}{RGB}{25,60,103}
\usepackage[colorlinks,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  bookmarksnumbered=true,pdfencoding=auto,psdextra,
  pdfauthor={Siddhartha Gadgil and Vamsi Pritham Pingali},
  pdftitle={Exterior vacuum magnetic fields cannot be exactly quasisymmetric and twisted}]{hyperref}
\input glyphtounicode
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cN}{\mathcal N}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\pa}{\partial}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\e}{\mathrm e}

\newcommand{\ph}{\varphi}
\newcommand{\nom}[1]{{\small\nolinkurl{#1}}}
\newcommand{\Plink}[2]{\href{https://github.com/siddhartha-gadgil/PlasmaLean/blob/exterior-rigidity-paper/#1}{\nom{#2}}}
\newcommand{\Fld}[1]{\Plink{PlasmaLean/Theory/Fields/#1.lean}{#1}}
\newcommand{\Dsg}[1]{\Plink{PlasmaLean/Design/#1.lean}{#1}}
\newcommand{\Proj}{\mbox{\textsc{PlasmaLean}}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.15em,itemsep=3pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}

\allowdisplaybreaks[1]
\title[Quasisymmetry and rotational transform]{Exterior vacuum magnetic fields cannot be\\ exactly quasisymmetric and twisted}
\author{Siddhartha Gadgil}
\address{Department of Mathematics, Indian Institute of Science, Bangalore 560012, India, and Emergence Research, Bangalore, India}
\email{gadgil@iisc.ac.in}
\author{Vamsi Pritham Pingali}
\address{Department of Mathematics, Indian Institute of Science, Bangalore 560012, India}
\email{vamsipingali@iisc.ac.in}
\thanks{OpenAI's ChatGPT and Anthropic's Claude played a substantial
role in the discovery and proof of these results and in the preparation
of this paper. We describe their contributions at the end.}
\date{}
\begin{document}
\begin{abstract}
One approach to nuclear fusion is to confine a hot plasma in a
stellarator. Can external coils make the magnetic field lines wind
both ways round a torus and at the same time give the field the
symmetry used to control the drift of charged particles?

Suppose the field of a compactly supported steady current is weakly
quasisymmetric on a ball in the unbounded vacuum region. Let a solid
torus have boundary in that region, with the field tangent and
nowhere zero on the boundary. We prove that every field line on
the boundary closes. The lines go either once
round the tube or once the long way, with no net turn in the other
direction. If the whole solid torus lies in the vacuum region,
only the latter possibility occurs.

The key is a rigidity theorem for exterior vacuum fields decaying
as $O(|x|^{-3})$. A differential identity on a ball forces the
field to be invariant under rotations about a line and perpendicular
to the circles of rotation. The roots of a binary form determine
the direction of the line. The next term of the expansion at
infinity fixes its position. For a rational vacuum field which
fails the decay hypothesis, the same identity rules out weak
quasisymmetry on every open set. All the numbered results, including the exterior rigidity theorem,
the theorem on field lines on a torus and the calculation for this
example, also have proofs in Lean.
\end{abstract}
\maketitle

\section{The question and the results}\label{intro}

One of the difficulties in producing energy by nuclear fusion is
to keep a very hot plasma away from the walls of its container.
A charged particle spirals round a magnetic field line. Why not
bend a tube into a circle and arrange that all the field lines
are circles going the long way round it? Unfortunately the centre
of the spiral, the \emph{guiding centre}, drifts. For one choice
of field direction positive ions drift upwards and electrons
downwards. Reversing the direction of travel along the line
does not help!

In 1951 Spitzer proposed bending the tube into a figure of eight
\cite{pppl,spitzer}. The idea was to let the drift on one part
of the journey compensate for that on another. This was the
origin of the \emph{stellarator}. In a modern stellarator one
shapes the external coils so that a field line winds round the
tube as it goes the long way round. A tokamak obtains this
winding with the help of a large current in the plasma
\cite{helander,ipw}.

The mean number of turns round the tube per circuit the long
way is the \emph{rotational transform} $\iota$. Why do we want
$\iota\ne0$? Picture a tube of circular cross-section. At the
top an upward drift takes an ion towards the wall. At the bottom
the very same drift takes it away from the wall. Our circular
field lines stay at a fixed height. Now imagine a field line
which starts at the top and makes half a turn round the tube
in each circuit ($\iota=1/2$). After one circuit it is at the
bottom. For an ion following this line the two changes in distance
from the wall can cancel.

There is a catch. On entering a region of stronger field a
particle can turn back before it ever reaches the other side.
Here an ideal tokamak has an advantage. By Noether's theorem,
rotational symmetry gives a conserved momentum. For the
guiding centre, one term in it measures the magnetic flux
labelling the nested tori to which the field is tangent.
The other is proportional to the velocity along the field.
At a turning point the latter vanishes, so to this order
successive turning points lie on the same torus. Can we retain this
advantage without rotational symmetry?

Boozer \cite{boozer81,boozer} observed that quite different
fields can give the same drift orbits. In suitable coordinates
one can ask that just the field \emph{strength} be independent
of one angle. This is the idea of \emph{quasisymmetry}. It leads
to an approximate conservation law for the guiding centre
\cite{approx,jacobson}. N\"uhrenberg and Zille \cite{nz} found
numerical examples of nearly quasisymmetric fields in 1988.
We give the short calculation of the drift between turning
points in Section~\ref{particles}.

Can the coils which provide a nonzero rotational transform
also give \emph{exact} quasisymmetry?
Consider just the vacuum field of the coils, before introducing
the plasma. Suppose the field is tangent and nowhere zero on
the surface of our tube and one line closes after going round
the tube once and the long way twice. We show that even
a small ball of quasisymmetry, possibly far from the tube, is
impossible. There is a proviso. We must be able to go from the
ball and from the surface of the tube to infinity without passing
through the currents. This is where the gaps between coils matter.

\subsection{A symmetry on a ball}
Let $D\subset\R^3$ be connected and open. By a \emph{vacuum field}
we mean a $C^2$ vector field on $D$ satisfying
$\dv B=\curl B=0$. We call it an \emph{exterior vacuum field} if
$B\not\equiv0$, $D$ contains the complement of a closed ball and
\[
                         B(x)=O(|x|^{-3})\quad\text{at infinity}.
\]
The field of a compactly supported steady current has this decay
(Proposition~\ref{currents}).

We use the following local version of \emph{weak quasisymmetry}
\cite{bkm,rhb}. On a nonempty open set $U\subset D$ we ask for a
nowhere zero $C^1$ vector field $\xi$ and a $C^2$ function $\psi$
such that
\begin{equation}\label{weak}
       \dv\xi=0,\qquad B\times\xi=-\nabla\psi,\qquad
       \xi(|B|)=0 .
\end{equation}
Here $|B|$ is required to be differentiable on $U$.
The flow of $\xi$ preserves volume and field strength. Wherever
$\dd\psi\ne0$, the fields $B$ and $\xi$ span the tangent planes to
the levels of $\psi$. We allow $\dd\psi$ to vanish, even identically.

\begin{theorem}[Exterior rigidity]\label{rigid}
If an exterior vacuum field is weakly quasisymmetric on $U$, there
is a line $L=c+\R a$, $|a|=1$, such that the generator of rotations
$K(x)=a\times(x-c)$ satisfies
\begin{equation}\label{rotation}
                  [K,B]=0,\qquad K\cdot B=0\qquad\text{on }D.
\end{equation}
\end{theorem}

The first equation says that rotating a point rotates the field
vector with it, for as long as the arc stays in $D$. In particular
$D$ itself need have no symmetry. The second equation says that a
field line off $L$ stays in a plane through $L$. One should keep
both equations in mind. In cylindrical coordinates $(R,\ph,z)$
the circular field $R^{-1}e_\ph$ satisfies the first about the
$z$-axis and violates the second. Its domain misses the entire axis.

\subsection{How to count the two turns}\label{requirements}
A surface to which $B$ is tangent is called a \emph{magnetic
surface}. Where do tori enter? A compact connected component
of a regular level of $\psi$ in \eqref{weak} is a magnetic torus.
Indeed $B,\xi$ form a tangent frame. The surface is therefore
orientable and, by Poincar\'e--Hopf, has Euler characteristic
zero. Hence it is a torus.
The flow of $\nabla\psi/|\nabla\psi|^2$ then carries it to
nearby levels since $\psi$ increases at unit speed.

The existence of a first torus is a separate hypothesis.
In fact no such compact component can lie in a ball contained
in $D$. There $B=\nabla f$, and at a maximum of $f$ on the
component we would have $0=\dd f(B)=|B|^2$, a contradiction.

Conversely, a magnetic torus need not be a level of $\psi$.
For the circular field above, $\xi=-e_z$ and $\psi=\log R$
satisfy \eqref{weak}. The levels are cylinders, yet every torus
of revolution about the $z$-axis is magnetic.

We assume only that $B$ is tangent and nowhere zero on a torus
$T$ of the following kind. It may even be disjoint from the
domain of $\psi$. Let $T=\pa V$,
where $V$ is the image of a smooth embedding of
$\overline{\mathbb D}\times S^1$ in $\R^3$ and $\mathbb D$ is
the unit disc. Write $E=\R^3\setminus\operatorname{int}V$.

Suppose a line on $T$ comes back to its starting point.
How many times did it go round the tube? It is tempting to
read off the answer from the embedding. But we can turn each
disc through the angle $\ph$ as we go round the $S^1$ factor
with angle $\ph$. This changes the answer by one turn per
circuit, without moving the tube at all.

The embedding of $T$ \emph{as a subset of space} resolves this
ambiguity. In Figure~\ref{winding}, $\mu$ bounds a disc inside
the tube, and $\lambda$ bounds one outside it. For a knotted tube
the latter may need a surface of higher genus. Thus take generators
of the following two kernels, with integral coefficients,
\begin{equation}\label{cycles}
 \begin{aligned}
 \Z\mu&=\ker\big(H_1(T)\longrightarrow H_1(V)\big),\\
 \Z\lambda&=\ker\big(H_1(T)\longrightarrow H_1(E)\big).
 \end{aligned}
\end{equation}
Mayer--Vietoris, using collars, identifies $H_1(T)$ with
$H_1(V)\oplus H_1(E)$ since $H_2(\R^3)=H_1(\R^3)=0$.
Thus $H_1(V)\simeq H_1(E)\simeq\Z$ and the two classes form
a basis, unique up to signs \cite{perrella}. They are usually called the meridian and
the preferred longitude. We fix their signs once and for all.

\begin{figure}[!ht]
\centering
\begingroup
\definecolor{deep}{HTML}{15334F}
\definecolor{long}{HTML}{076A7B}
\definecolor{merid}{HTML}{BC441F}
\definecolor{flow}{HTML}{623F8D}
\definecolor{pale}{HTML}{E3EFF3}
\begin{tikzpicture}[font=\small,line cap=round,line join=round,>=stealth,text=deep]
\path[use as bounding box] (0,0) rectangle (15.52,4.92);
\draw[deep!20,line width=.46pt] (7.38,.15)--(7.38,4.81);
\begin{scope}[shift={(3.49,2.37)},scale=1.1]
\pgfmathsetmacro{\ssin}{sin(34)}
\pgfmathsetmacro{\ccos}{cos(34)}
\def\outline#1{plot[domain=0:360,samples=121,variable=\t,smooth cycle]
({1.86*cos(\t)+(#1)*.49*\ssin*cos(\t)/sqrt(1-(\ccos*cos(\t))^2)},
 {1.86*\ssin*sin(\t)+(#1)*.49*sin(\t)/sqrt(1-(\ccos*cos(\t))^2)})}
\def\topcircle{(0,{.49*\ccos}) ellipse[x radius=1.86cm,y radius={1.86*\ssin cm}]}
\shade[even odd rule,top color=pale!55,middle color=pale,bottom color=long!58!deep!85,
shading angle=12] \outline{1} \topcircle;
\shade[even odd rule,top color=long!70!deep,middle color=long!32!pale,bottom color=pale!55,
shading angle=12] \topcircle \outline{-1};
\draw[deep!80,line width=.51pt] \outline{1};
\draw[deep!80,line width=.51pt] \outline{-1};
\draw[white,line width=2.5pt] \topcircle;
\draw[long,line width=1.35pt] \topcircle;
\draw[long,->,line width=1.65pt] plot[variable=\t,domain=68:94,samples=16]
({1.86*cos(\t)},{1.86*\ssin*sin(\t)+.49*\ccos});
\draw[long,->,line width=1.65pt] plot[variable=\t,domain=250:283,samples=16]
({1.86*cos(\t)},{1.86*\ssin*sin(\t)+.49*\ccos});
\pgfmathsetmacro{\cutangle}{-40}
\pgfmathsetmacro{\vis}{atan(\ssin/(-\ccos*sin(\cutangle)))}
\def\sectioncurve#1#2{plot[variable=\t,domain=#1:#2,samples=65,smooth]
({(1.86+.49*cos(\t))*cos(\cutangle)},
 {(1.86+.49*cos(\t))*\ssin*sin(\cutangle)+.49*\ccos*sin(\t)})}
\draw[merid!90!deep,dash pattern=on 2pt off 1.55pt,line width=.8pt]
\sectioncurve{\vis+90}{\vis+270};
\draw[white,line width=2.6pt]\sectioncurve{\vis-90}{\vis+90};
\draw[merid,line width=1.4pt]\sectioncurve{\vis-90}{\vis+90};
\draw[merid,->,line width=1.7pt]\sectioncurve{5}{52};
\draw[long,thin] (-1.315,1.141)--(-1.90,1.75)--(-2.06,1.75);
\node[long,anchor=east,inner sep=1.5pt] at (-2.06,1.75) {$\lambda$};
\draw[merid,thin] (1.701,-1.064)--(2.18,-1.63)--(2.35,-1.63);
\node[merid,anchor=west,inner sep=1.5pt] at (2.35,-1.63) {$\mu$};
\end{scope}
\begin{scope}[shift={(8.64,1.05)}]
\fill[flow!3] (0,0) rectangle (6,3);
\draw[deep!35,thin] (0,3)--(6,3)--(6,0);
\draw[deep!42,thin,dashed] (3,0)--(3,3);
\draw[long,->,line width=.92pt] (0,0)--(6.58,0);
\draw[merid,->,line width=.92pt] (0,0)--(0,3.55);
\node[long] at (3,-.70) {Turns along $\lambda$};
\node[merid,anchor=west] at (.12,3.46) {Turns along $\mu$};
\node[below left,inner sep=3pt] at (0,0) {$0$};
\node[below] at (3,0) {$1$};
\node[below] at (6,0) {$2$};
\node[left] at (0,3) {$1$};
\draw[flow,line width=1.13pt] (0,0)--(6,3);
\draw[flow,->,line width=1.45pt] (1,.5)--(1.87,.935);
\draw[flow,->,line width=1.45pt] (4,2)--(4.87,2.435);
\fill[flow] (0,0) circle (1.68pt) (6,3) circle (1.68pt);
\node[flow] at (4.70,.85) {$\displaystyle\iota=\frac12$};
\end{scope}
\end{tikzpicture}%
\endgroup
\caption{A field line of class $\mu+2\lambda$ makes one
turn round the tube and two the long way. The graph on the
right shows its lift, with both angles measured in turns.
The endpoints represent the same point of $T$.}\label{winding}
\end{figure}

Choose a parametrisation $F\colon(\R/\Z)^2\longrightarrow T$
whose two coordinate circles give $\mu,\lambda$, respectively.
We can always arrange this by an integral linear change of
parameters. For a solution $\dot x=B(x)$ on $T$, lift
$F^{-1}(x(t))$ to $(\theta(t),\ph(t))\in\R^2$. The two
net turns up to time $t$ are
\[
       P(t)=\theta(t)-\theta(0),\qquad Q(t)=\ph(t)-\ph(0).
\]
They count the poloidal and toroidal turns, respectively. A change
of parametrisation preserving the chosen basis adds a bounded
amount to each count. Indeed, the difference of the two maps from
$T$ to $(\R/\Z)^2$ induces zero on $H_1$, so it lifts to a map
from the compact torus to $\R^2$.

We say that the \emph{rotational transform} on $T$ is $\iota\in\R$
if for every starting point
\begin{equation}\label{turns}
       |Q(t)|\longrightarrow\infty,\qquad
       \frac{P(t)}{Q(t)}\longrightarrow\iota
       \qquad(t\longrightarrow+\infty).
\end{equation}
Thus all lines must give the same limit. When the two mean winding
rates exist and the second is nonzero, this is their ratio
\cite{windings}. On a closed line of class $p\mu+q\lambda$ we
get $p/q$ if $q\ne0$. When $q=0$ the denominator stays bounded
and the transform is undefined. Merely knowing where the line
returns after one toroidal turn loses any integral number of
poloidal turns \cite{lopez,ws}.

\begin{theorem}[Field lines on a torus]\label{twist}
Under the hypotheses of Theorem~\ref{rigid}, suppose that $T\subset D$
is a magnetic torus on which $B$ is nowhere zero. Every field line
on $T$ is closed. Oriented by $B$ and traversed once, the lines
all represent the same class. There are just two possibilities.
\begin{enumerate}
\item The class is $\pm\mu$. The rotational transform is undefined.
\item The class is $\pm\lambda$. The rotational transform is zero.
\end{enumerate}
If $V\subset D$, only \textup{(ii)} is possible.
\end{theorem}

In particular, the line drawn in Figure~\ref{winding} cannot occur.
The distinction between the two cases matters. On a round torus
about $L$, perpendicularity to the circles of rotation would make
every field line follow a small circle. It would make no progress
at all the long way round. We do not assume that the solid torus
bounded by a magnetic surface is free of current.

If a field line starts close to $T$, will it stay close?
For a general analytic divergence-free field on $\R^3$,
Enciso, Luque and Peralta-Salas
\cite[Definition~6.1 and Corollary~6.3]{elp} give a sufficient
condition. Suppose we can choose an analytic parametrisation $F$
as above in which $\dot\theta$ and $\dot\ph$ are constant on $T$,
with $\dot\ph\ne0$. Then \eqref{turns} gives
$\iota=\dot\theta/\dot\ph$. Their hypothesis on the winding
is stronger than $\iota\ne0$. It excludes all rational values,
including $1/2$ in Figure~\ref{winding}, and also irrational
numbers too well approximated by rationals.

With a further twist condition on how the field varies across
$T$, they prove that there are magnetic tori arbitrarily close
to $T$ on both sides. Choose one on each side. A field line
starting between them stays there for all time. Indeed, it
cannot cross either torus since the unique field line through
each point of that torus lies on it. A charged particle can
still drift across it.

\subsection{Where the line of symmetry comes from}\label{guide}
Neither $\xi$ nor $\psi$ need be defined near infinity. We
eliminate them. Write $Bf=B\cdot\nabla f$ and set
\begin{equation}\label{rank}
 q=|B|^2,\quad p=Bq,\quad w=Bp,\qquad
 \cR(B)\,\dd x_1\wedge\dd x_2\wedge\dd x_3
                 =\dd q\wedge\dd p\wedge\dd w.
\end{equation}
The symmetry commutes with $B$. Hence it annihilates $q$ and
its first two derivatives along a field line. Their differentials
have a common kernel direction. It is the identity $\cR(B)=0$
that travels to infinity by real analyticity.

There the field is the gradient of a harmonic function. If its
first term is a dipole, say $x_3/|x|^3$, we can already guess the
direction of the axis. But the dipole may vanish. The first term
then has the form $H(x)/|x|^{2\ell+1}$ for a homogeneous harmonic
polynomial $H$ of degree $\ell>1$. In general such a polynomial
has no axis of symmetry.

Here is the useful accident. The denominators single out the
complex conic $x_1^2+x_2^2+x_3^2=0$ in $\CP^2$. A harmonic
polynomial is determined by its restriction to this conic. There
are $2\ell$ zeros counted with multiplicity. The equation
$\cR(B)=0$ and harmonicity give two ways of computing the order
of $\nabla H\cdot\nabla H$ at a zero of $H$. Comparing them
shows that each zero of $H$ has multiplicity $\ell$. The two
points thus obtained determine the direction of the axis.

What about its position? Even the translated dipole
\[
 \frac{x_3}{|x-ce_1|^3}
       =\frac{x_3}{|x|^3}+\frac{3c x_1x_3}{|x|^5}
           +O(|x|^{-4})
\]
has a second term which breaks the symmetry about the $z$-axis.
We choose the origin so as to remove this freedom at the outset.
If a later term breaks the symmetry, the first such term satisfies
a linear equation. In a plane through the axis the only possible
solutions are precisely the two derivatives obtained by translation.
This is the main step of Section~\ref{multipoles}.

Only now do we use the torus (Section~\ref{geometry}). A plane through
the axis cuts the torus in closed field lines if the intersection
is transverse. The disc bounded by an innermost curve tells us
which of the two turns is missing. To pass from one such line to
all lines we use two consequences of the vacuum equations.
Nearby lines close by conservation of area with a weight in the
plane. The circulation of the field fixes a common period after
a change of speed.

The explicit field in Section~\ref{example} has circulation $2\pi$
on arbitrarily large circles. The decay hypothesis fails, yet
\eqref{rank} still helps. At one rational point $\cR(B)$ is $3$
modulo $11$. This rules out exact quasisymmetry in every ball.
We also determine how fast the errors in \eqref{weak} can tend to
zero as a ball about this point shrinks.

\subsection{Relation with earlier work}
In Boozer angles \cite{boozer81,boozer,rsb} the field lines on
each torus are straight and $B^\flat$ restricts to a form with
constant coefficients. Quasisymmetry asks that $|B|$ depend on
the torus and on a single fixed integral linear combination of
the two angles. See Landreman and Paul \cite{lp} and Wechsung
et al.\ \cite{coils} for close numerical approximations.

Garren and Boozer \cite{gb0,gb} found an overdetermined system
at third order in an expansion about a closed magnetic axis.
The conjecture associated with their work concerns exact
quasisymmetry in a volume in magnetohydrostatic equilibrium.
For constructions and obstructions near an axis or a surface see
\cite{jsl,ls,ph,surface,dzw}. Other approaches vary the force
balance equation \cite{cdg}, prescribe the symmetry \cite{admiss},
or study the field strength along a line \cite{kdv}.

In a recent preprint Zhang \cite[Definition~1.1, Theorem~1.3 and
Corollary~1.7]{zhang} proves axisymmetry under global hypotheses
on a solid torus and excludes vacuum equilibria satisfying those
hypotheses. In particular the symmetry preserves the one-form
dual to $B/|B|$, the flux levels are nested around a closed
magnetic axis, and the pressure is constant on them. No extension
to infinity is assumed there. Our hypothesis at infinity lets us
work with \eqref{weak} on a ball, without an axis or a foliation
given in advance. It also gives the orthogonality in
\eqref{rotation}. Our proof is independent of that preprint.

\subsection*{Acknowledgements}
Both authors acknowledge partial support from the DST FIST
program--2021 \mbox{[TPN-700661]}. The second-named author
(Pingali) is also grateful to ANRF for support via a MATRICS
grant \mbox{(ANRF/ARGM/2025/000313/MTR)}. The first-named author (Gadgil)
thanks Emergence AI, a grant from Renaissance Philanthropy and the
Indian Institute of Science for the AI tokens used in this work.

\Needspace{12\baselineskip}
\section{From a symmetry to an equation for the field}\label{setting}

\begin{proposition}\label{rankzero}
For a vacuum field on any connected open $D$, weak
quasisymmetry on a nonempty open subset implies $\cR(B)=0$
throughout $D$.
\end{proposition}
\begin{proof}
Let $\omega$ be the volume form. Both $B$ and $\xi$ preserve it,
and $\iota_\xi\iota_B\omega=-\dd\psi$. Hence
\begin{equation}\label{commute}
 \iota_{[\xi,B]}\omega
   =\mathcal L_\xi(\iota_B\omega)
   =\dd(\iota_\xi\iota_B\omega)=0 .
\end{equation}
As $\xi q=0$, we have $\xi p=B(\xi q)=0$ and $\xi w=B(\xi p)=0$.
This proves the assertion on the open set, since $\xi$ never
vanishes there. Each component of $B$ is harmonic, so the
coefficient in \eqref{rank} is real analytic on $D$.
\end{proof}

The determinant is polynomial in $B$ and its derivatives through
order three. In particular, we can use it even where $|B|$ fails
to be differentiable. For exterior fields we shall prove the
converse in the following precise sense.

\begin{theorem}\label{rankrig}
Suppose $B$ is an exterior vacuum field and $\cR(B)=0$ on a nonempty
open $U\subset D$. Then \eqref{rotation} holds throughout $D$,
and every nonempty open subset of $D$ contains a ball on which
\eqref{weak} holds.
\end{theorem}

Combining the first conclusion with Proposition~\ref{rankzero}
proves Theorem~\ref{rigid}. Before proving Theorem~\ref{rankrig}
in Section~\ref{multipoles}, we clarify two of the hypotheses.

\subsection{Which vacuum component?}
\begin{proposition}\label{currents}
Let $J\in C^1_c(\R^3,\R^3)$ satisfy $\dv J=0$. Its Biot--Savart
field is a vacuum field off $\operatorname{supp}J$ and is
$O(|x|^{-3})$ at infinity.
\end{proposition}
\begin{proof}
In units with permeability one, put $G(x)=(4\pi|x|)^{-1}$,
$A=G*J$ and $B=\curl A$. Then $\dv A=G*(\dv J)=0$ and
$-\Delta A=J$, giving the vacuum equations off the support.
The extra power of decay comes from
$\int J_i=\int\dv(y_iJ)=0$. Indeed
\[
 B(x)=\int_{\R^3}\big(\nabla G(x-y)-\nabla G(x)\big)
                                      \times J(y)\,\dd^3y .
\]
For $|x|>2|y|$ the difference is $O(|y|\,|x|^{-3})$ by
homogeneity of $D^2G$. This applies to the whole support of $J$
when $|x|$ is sufficiently large.
\end{proof}

Thus for any number of coils of positive thickness we take the
unbounded component of the complement of their current support.
If it contains a magnetic torus as in Theorem~\ref{twist}, the
field there is automatically nontrivial. A path to infinity in the
vacuum suffices. We never have to move a whole torus through a gap.

\subsection{Two uses of the word strong}
In the usual strong condition the generator also preserves
$B^\flat=B\cdot\dd x$ \cite{bkm,rhb,jacobson}. In vacuum,
$\mathcal L_u B^\flat=\dd(B\cdot u)$. With $u=-\xi$, the convention
called \nom{StrongQS} in \Proj{} \cite{plasma} allows this inner
product to vary between surfaces. Its equations are
\begin{equation}\label{sq}
 B\times u=\nabla\psi,\qquad \dv u=0,\qquad B\cdot u=C_s(\psi)
\end{equation}
with $u$ nowhere zero, $u,C_s$ of class $C^1$ and $\psi$ of
class $C^2$. For instance $B=(0,0,1)$, $u=(0,-1,x_1)$ and
$\psi=x_1$ satisfy \eqref{sq}, while
$\mathcal L_u B^\flat=\dd x_1$.

\begin{proposition}\label{strong}
For a vacuum field, \eqref{sq} implies \eqref{weak} with
$\xi=-u$ wherever $B\ne0$.
\end{proposition}
\begin{proof}
Equation~\eqref{commute} gives $[u,B]=0$. Thus
\[
 u(|B|^2)=(\mathcal L_u B^\flat)(B)
          =C_s'(\psi)B(\psi)=0 .\qedhere
\]
\end{proof}

On an interval where $C_s$ has no zeros one may even divide
$u$ by $C_s(\psi)$ and replace $\psi$ by $F(\psi)$ with
$F'=1/C_s$. The new generator is divergence-free since $u\psi=0$,
and its inner product with $B$ is one.

\Needspace{13\baselineskip}
\section{Finding the axis of rotation}\label{multipoles}

Here we prove Theorem~\ref{rankrig}. By analyticity we have
$\cR(B)=0$ on $D$. We shall use a potential only near infinity.
A loop in the rest of $D$ may link a coil and have nonzero
circulation.

\subsection{The first term at infinity}
The exterior of a ball is simply connected. Write $B=\nabla\Phi$
there. Integration along rays and along arcs of length at most
$\pi r$ on $|x|=r$ shows that $\Phi$ has a common limit at
infinity. Subtract it. Then $\Phi=O(r^{-2})$.

\begin{lemma}\label{kelvin}
For some $\ell\ge1$ there is a convergent expansion
\begin{equation}\label{series}
 t^{-\ell-1}\Phi(x/t)=\sum_{j\ge0}t^j\Phi_j(x),\qquad
 \Phi_j(x)=\frac{H_{\ell+j}(x)}{|x|^{2\ell+2j+1}},
\end{equation}
where $H_d$ is a homogeneous harmonic polynomial of degree $d$
and $H_\ell\ne0$. For small positive $t$ it holds with all
derivatives on compact subsets of $\R^3\setminus\{0\}$.
Every coefficient of $\cR$ applied to the gradient of this
series is zero.
\end{lemma}
\begin{proof}
The Kelvin transform $|y|^{-1}\Phi(y/|y|^2)$ is harmonic off
the origin and $O(|y|)$ there. Remove the singularity and take
its Taylor series \cite[Chapters 2, 4 and 5]{abr}. Comparing
degrees shows that each term is harmonic. Some term is nonzero,
as otherwise $B$ would vanish on $D$. Inverting gives
\eqref{series}, including convergence of derivatives.
Dilating the argument and scaling the potential preserve the
vanishing of \eqref{rank}. Its coefficient is a polynomial in
derivatives of the potential, so we may compare powers of $t$.
\end{proof}

In particular $\cR(\nabla\Phi_0)=0$. We first extract the
direction of the axis from just this equation.

\subsection{Removing the denominators}\label{weights}
Put
\[
 S=x_1^2+x_2^2+x_3^2,\qquad H=H_\ell,\qquad
 m=2\ell+1,\qquad G=\nabla H\cdot\nabla H .
\]
Thus $\Phi_0=S^{-m/2}H$. We work over $\C$, extending the dot
product bilinearly. The cone $\cN=\{S=0\}$ has no nonzero real
points. Why is it useful?

First, a homogeneous harmonic polynomial is determined by its
restriction to $\cN$. Indeed a polynomial vanishing there is
divisible by $S$ (divide in $x_3$ and evaluate the linear remainder
at the two roots for generic $x_1,x_2$). If $H=S^aP$ with $a\ge1$
maximal and $P$ homogeneous of degree $d$, then
\[
  0=\Delta H=S^{a-1}\big(2a(2d+2a+1)P+S\Delta P\big)
\]
contradicts maximality. Apply this to a difference.

Second, we can compare the zeros of $H$ on the cone with those
of $G$. Why should $G$ enter? The very first differentiation gives
$S^{m+1}q=mH^2+SG$ for the field $\nabla\Phi_0$. Thus $G$
is what remains after removing the leading term and dividing by $S$.

\begin{lemma}\label{coneformula}
At each $x\in\cN\setminus\{0\}$ and for every $v$ with $x\cdot v=0$,
\begin{equation}\label{coneidentity}
          \ell H(x)\,\dd G_x(v)=2(\ell-1)G(x)\,\dd H_x(v).
\end{equation}
\end{lemma}
\begin{proof}
Let us work backwards. Euler's identity gives
\[
  (\dd H\wedge\dd G)_x(x,v)
     =\ell H(x)\,\dd G_x(v)-2(\ell-1)G(x)\,\dd H_x(v).
\]
Thus \eqref{coneidentity} will follow if $\dd H\wedge\dd G$
vanishes on pairs of vectors tangent to $S=0$. Equivalently,
we want $\dd S\wedge\dd H\wedge\dd G=0$ at points of the
punctured cone. Where $H\ne0$ we may use $H^2$ in place of $H$,
and the formula for $q$ gives us precisely this square.

By \eqref{rank} we have $\dd q\wedge\dd p\wedge\dd w=0$.
The chain rule gives the same identity for any three functions
$X,Y,Z$ of $q,p,w$. We need $X$ to agree with $S$ to first
order along the cone. For $Y,Z$ it suffices to recover the
\emph{values} of $H^2,G$ there, since wedging with $\dd S$
will discard any multiples of $\dd S$ in their differentials.

Differentiating twice more along $\nabla\Phi_0$ we obtain
\begin{equation}\label{numtab}
\begin{aligned}
 S^{m+1}q       &=mH^2+SG,\\
 S^{3m/2+2}p    &=m(3m+1)H^3+6mSHG+O(S^2),\\
 S^{2m+3}w      &=m(3m+1)(5m+2)H^4+9m(5m+1)SH^2G+O(S^2).
\end{aligned}
\end{equation}
For verification, the new numerator obtained from $S^{-a}P$,
with $P$ homogeneous of degree $d$, is
\[
     (2a(m-\ell)-md)HP+S\nabla H\cdot\nabla P
\]
over $S^{a+m/2+1}$. Thus a multiple of $S^2$ in a numerator
remains one at the next step.

The powers of $H$ cancel in $q^3/p^2$, leaving a simple zero
in $S$. In $qw/p^2$
both powers cancel. Subtracting the constant term then exposes
$SG/H^2$. Thus, near a point of the cone where $H\ne0$, put
\[
 X=\frac{(3m+1)^2}{m}\frac{q^3}{p^2},\qquad
 Y=\frac{qX^{m+1}}m,\qquad
 Z=\frac{Y}{cX}\left(\frac{3m+1}{5m+2}\frac{qw}{p^2}-1\right),
\]
where $c=(2-4m)/(m(3m+1)(5m+2))\ne0$. By \eqref{numtab}
the expression in parentheses is $cSG/H^2+O(S^2)$.
Hence these are rational functions, regular
near the point in question, with
\begin{equation}\label{regular}
          X=S+O(S^2),\qquad Y=H^2+O(S),\qquad Z=G+O(S).
\end{equation}
Here $O(S^k)$ denotes $S^k$ times a regular function. All square
roots have disappeared.

By the chain rule $\dd X\wedge\dd Y\wedge\dd Z=0$ wherever
the substitution is defined over $\R$, hence as a rational identity
over $\C$. At $S=0$ the errors in $\dd Y,\dd Z$ are multiples
of $\dd S$ and $\dd X=\dd S$. Consequently
\begin{equation}\label{ambient}
      0=2H\,\dd S\wedge\dd H\wedge\dd G\qquad\text{at }S=0.
\end{equation}
As $S$ has rank three the cone is irreducible. We may cancel
$2H$ on a dense open subset and extend by continuity.

This is an equality of \emph{ambient} forms at points of the
cone. Its pullback would tell us nothing. Choose $u$ with
$\dd S_x(u)=1$ and insert $(u,x,v)$ in the three-form. We get
$(\dd H\wedge\dd G)_x(x,v)=0$, as desired.
\end{proof}

\subsection{The direction of the axis}\label{cone}
The projectivisation of $\cN$ is a conic. We use the classical
description of spherical harmonics by binary forms
\cite{dennis,kw}. The point is to count the multiplicity of
a root in two ways.

\begin{lemma}\label{binary}
There is a real unit vector $e$ such that $H|_{\cN}$ is a
nonzero multiple of $(e\cdot x)^\ell|_{\cN}$. In particular $H$
is invariant under rotations fixing $e$.
\end{lemma}
\begin{proof}
Parametrise the conic by
$[u:v]\mapsto[u^2-v^2:\ii(u^2+v^2):2uv]$.
This is the quadratic Veronese embedding in different coordinates.
The restriction of $H$ is a nonzero binary form of degree $2\ell$.
Complex conjugation on the conic has no fixed points and preserves
its zero divisor. In particular the multiplicity $\nu$ of any
root satisfies $1\le\nu<2\ell$.

Use the affine chart
\[
 N(t)=\tfrac12(1-t^2,\ii(1+t^2),2t),\qquad P=H\circ N.
\]
We may take the root under consideration to be finite, rotating
the real coordinates if necessary. Indeed the real and imaginary
parts of a nonzero null vector are orthogonal and have equal
length.

\Needspace{13\baselineskip}
To compute $G\circ N$ we need the derivative of $H$ transverse
to the cone. Here one must take a little care with the trace.
The frame $N,N',N''$ is not orthonormal. Its only nonzero
pairings, up to symmetry, are
\[
             N\cdot N''=-1,\qquad N'\cdot N'=1 .
\]
Thus the dual frame for the bilinear dot product is
$-N'',N',-N$. Write $A=\nabla^2 H$ at $N(t)$.
Contracting the Hessian with the frame and its dual gives
\[
 0=\Delta H=A(N,-N'')+A(N',N')+A(N'',-N)
           =A(N',N')-2A(N,N'').
\]
Differentiating Euler's identity in the direction $V$ gives
$A(N,V)=(\ell-1)\dd H(V)$. Hence the chain rule gives
\[
 P''=A(N',N')+\dd H(N'')
     =2A(N,N'')+\dd H(N'')=(2\ell-1)\dd H(N'').
\]
We now know all three derivatives. Using the same dual frame
and $\dd H(N)=\ell P$, $\dd H(N')=P'$ yields
\begin{equation}\label{binaryG}
 G\circ N=\big(\dd H(N')\big)^2-2\dd H(N)\dd H(N'')
         =(P')^2-\frac{2\ell}{2\ell-1}PP''.
\end{equation}

If $P$ starts with $a(t-t_0)^\nu$, the coefficient of
$(t-t_0)^{2\nu-2}$ on the right is
$a^2\nu(2\ell-\nu)/(2\ell-1)\ne0$. Thus $G\circ N$ has order
$2\nu-2$. On the other hand, \eqref{coneidentity} along $N$ gives
\[
 \ell\,\frac{\dd(G\circ N)}{G\circ N}
          =2(\ell-1)\frac{\dd P}{P}.
\]
Taking residues gives $\ell(2\nu-2)=2(\ell-1)\nu$, so $\nu=\ell$.

There are exactly two roots, conjugate to one another. The two
lines they represent span the complexification of a real plane.
Take a real unit normal $e$ to this plane. The binary forms of
$H$ and $(e\cdot x)^\ell$ have the same divisor and hence are
proportional. For any rotation $g$ fixing $e$, the harmonic
polynomial $H-H\circ g$ now vanishes on $\cN$. The observation
at the start of Section~\ref{weights} finishes the proof.
\end{proof}

If the expansion stopped at $\Phi_0$, we would be done.
Indeed $|x|$ is invariant under every rotation, so
Lemma~\ref{binary} makes $\Phi_0$ invariant under rotations
about $\R e$. Its gradient rotates with the point and is
perpendicular to the circles of rotation. These are precisely
the two identities \eqref{rotation} near infinity, and analyticity
would give them on $D$. With higher terms present, even a
translation of the dipole in Section~\ref{guide} shows why we
have so far found only the \emph{direction} of the axis.

\subsection{Choosing the origin before looking at the remaining terms}\label{origin}
Take $e=e_3$ and write $R=(x_1^2+x_2^2)^{1/2}$, $z=x_3$.
Set $f(R,z)=\Phi_0(R,0,z)$. To find the line parallel to $e_3$
we only have to translate in the first two coordinates.
There is a convenient way to do this without knowing anything
about the symmetries of $\Phi_1$.

\begin{lemma}\label{centre}
There is a unique $c\perp e_3$ for which the expansion about $c$
has
\begin{equation}\label{normal}
                \pa_{x_1}\Phi_1(e_3)=\pa_{x_2}\Phi_1(e_3)=0 .
\end{equation}
Its leading term is unchanged.
\end{lemma}
\begin{proof}
Replacing $x$ by $x+tc$ in \eqref{series} replaces $\Phi_1$ by
$\Phi_1+\pa_c\Phi_0$. The transverse Hessian of $\Phi_0$ at $e_3$
is a scalar matrix by rotation invariance, and its scalar is
\[
 f_{RR}(0,1)=-\tfrac12 f_{zz}(0,1)
            =-\tfrac12(\ell+1)(\ell+2)H(e_3)
\]
by harmonicity and homogeneity. This is nonzero. Indeed $H$ is a
polynomial in $R^2,z$. If its lowest power of $R$ were $R^{2a}$
with $a>0$, the transverse Laplacian would give an uncancelled
term of degree $2a-2$ in $R$. This proves existence and uniqueness
by solving two linear equations.
\end{proof}

\Needspace{19\baselineskip}
\subsection{The first term that could fail to be symmetric}\label{linear}
With this origin, suppose $\Phi_j$ is the first term of
\eqref{series} depending on the cylindrical angle $\ph$ in radians.
What does the determinant tell us about $\Phi_j$?

For a function $f$ in the $(R,z)$-plane let $V(f)$ be the column
$(q,p,w)^t$ obtained by applying $f_R\pa_R+f_z\pa_z$ successively
to $f$. Write
\[
    \dot V[g]=\left.\frac{\dd}{\dd s}\right|_{s=0}V(f+sg),
             \qquad V=V(f).
\]
Translating $f$ translates $V(f)$, so $\dot V[f_R]=V_R$ and
$\dot V[f_z]=V_z$. Each choice repeats a column in the
determinant below. Are there other solutions?

\begin{lemma}[Translations in a plane]\label{plane}
Let $S=R^2+z^2$ and $f=S^{-m/2}H(R,0,z)$ as above.
Suppose $g=S^{-m/2-j}E(R,z)$, where $j\ge1$ and $E$ is a
nonzero homogeneous polynomial of degree $\ell+j$. If
\begin{equation}\label{column}
                   \det(V_R,V_z,\dot V[g])=0 ,
\end{equation}
then $j=1$ and $g$ is a linear combination of $f_R$ and $f_z$.
\end{lemma}
\begin{proof}
We allow complex coefficients. At $(R,z)=(\ii,1)$ we have $S=0$ and
$H(\ii,0,1)\ne0$ by Lemma~\ref{binary}. Let $b$ be the order of
$E(R,1)$ at $\ii$, possibly zero. Comparing leading powers of
$R-\ii z$ in \eqref{column} gives
\begin{equation}\label{orders}
       j(j-1)+2(m-1)b(j-1)+(m-1)^2b(b-1)=0 .
\end{equation}
Appendix~\ref{computation} gives the calculation. Only the leading
monomials in $z+\ii R,z-\ii R$ enter it.

All three summands are nonnegative integers. Hence $j=1$ and
$b\le1$. In particular, a solution is determined by the two
numbers $E(\ii,1)$ and $E_R(\ii,1)$, since a nonzero difference
could not have a double zero. Thus the solution space has
dimension at most two. Both $f_R$ and $f_z$ have the required
denominator and numerator degree for $j=1$. They are independent,
since $f_R(0,1)=0$, $f_z(0,1)\ne0$ and $f_{RR}(0,1)\ne0$
by the proof of Lemma~\ref{centre}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{rankrig}]
Consider the three columns of the differential of $(q,p,w)$
in the directions $\pa_R,\pa_z,\pa_\ph$, for $R>0$, using the
whole series \eqref{series}. The last column is zero through order
$j-1$. In the coefficient of $t^j$ in the determinant we must
therefore take the first two columns at order zero. What is the
last column at order $j$?

Any contribution involving only earlier terms disappears on
differentiating in $\ph$. The term $\Phi_j$ can occur just once,
with $\Phi_0$ in every other factor. Moreover, the angular part
$R^{-2}A_\ph B_\ph$ of any gradient product vanishes to first
order in a variation about two angle-independent functions.
We can consequently compute this variation in the plane, with
$\ph$ held fixed. Since its coefficients are independent of $\ph$,
the last column at order $j$ is exactly
\[
                  \dot V[g],\qquad
                  g(R,z)=\pa_\ph\Phi_j(R,\ph,z).
\]
This proves \eqref{column} for every angle. Fix one with $g\ne0$.
Its numerator is homogeneous of degree $\ell+j$, so Lemma~\ref{plane} gives
$j=1$ and $g=A f_R+C f_z$. But $g(0,1)=0$ since the point
on the axis is independent of $\ph$, and $g_R(0,1)=0$ by
\eqref{normal}. The first equality gives $C=0$ and the second
$A=0$, a contradiction. This is why we chose the origin first.

By convergence the potential is rotationally invariant near
infinity about $L=c+\R e_3$ in the original coordinates. There
$K\cdot B=K\Phi=0$. The identity extends throughout $D$ by
analyticity. Since $DK$ is skew and $DB$ symmetric,
\[
       \nabla(K\cdot B)=(DK)^t B+(DB)^tK=[K,B].
\]
Finally take a small ball in the prescribed open set avoiding
$L$ and the zeros of $B$. Such a ball exists by analyticity.
The rotation field $K$ preserves volume and $|B|$, since its flow
is isometric and commutes with $B$. Reading \eqref{commute}
backwards, $\iota_K\iota_B\omega$ is closed on the ball. The
Poincar\'e lemma supplies $\psi$ in \eqref{weak} with $\xi=K$.
\end{proof}

\Needspace{17\baselineskip}
\section{What the plane of a field line tells us}\label{geometry}

A plane cannot contain a field line dense on $T$. Why should
it also rule out the closed line in Figure~\ref{winding}, which
winds once round the tube in two circuits?

\begin{proof}[Proof of Theorem~\ref{twist}]
On the line $L$ of Theorem~\ref{rigid}, $[K,B]=0$ gives
$a\times B=0$. A trajectory meeting $L$ stays on it by uniqueness.
On $T$ it would move in one direction along $L$ at speed at least
$\min_T|B|>0$, contradicting compactness. Thus $T$ misses $L$.
By $K\cdot B=0$ each field line has constant angle about $L$.

\smallskip
\noindent\emph{One closed line suffices to determine the class.}
The angle map $T\to S^1$ is nonconstant since $T$ cannot lie in a
plane. Its image contains an arc. Take a regular value in this arc
by Sard's theorem. The corresponding open half-plane with edge $L$
cuts $T$ in finitely many circles. Each is a field line since
$B$ is tangent and nowhere zero.

Choose an innermost circle $C$. Its planar disc is contained in
the half-plane and has interior disjoint from $T$. Hence the disc
lies in $V$ or in $E$ (Figure~\ref{discs}). It need not lie in $D$.
Since $\curl B=0$, the one-form $\beta=B^\flat|_T$ is closed.
Orienting $C$ by the flow we have
\begin{equation}\label{period}
         \int_C\beta=\int_0^{\operatorname{period}(C)}
                                      |B(x(t))|^2\,\dd t>0 .
\end{equation}
Thus $C$ is homologically nontrivial and, being simple, represents
a primitive class. By \eqref{cycles} this class is $\pm\mu$ for
a disc in $V$ and $\pm\lambda$ for one in $E$. If $V\subset D$,
Stokes' theorem on a disc in $V$ would contradict \eqref{period}.
Any other closed field line is disjoint from $C$ and has nonzero
class by the same integral. Disjoint essential simple curves on a
torus are parallel, and positivity in \eqref{period} fixes the sign.

\begin{figure}[!ht]
\centering
\begingroup
\definecolor{diskink}{HTML}{15334F}
\definecolor{disklong}{HTML}{076A7B}
\definecolor{diskmer}{HTML}{BC441F}
\definecolor{diskfill}{HTML}{D5E8EF}
\begin{tikzpicture}[font=\small,>=stealth,text=diskink,
                    line join=round,line cap=round]
\foreach \off in {0,7.78}{
\begin{scope}[shift={(\off,0)}]
\draw[very thin,diskink!24] (.42,-1.38) -- (7.16,-1.38)
                            (.42,1.38) -- (7.16,1.38);
\draw[diskink,line width=1.0pt] (.42,-1.52)--(.42,1.52);
\node[left,inner sep=2pt] at (.42,.97) {$L$};
\end{scope}}
\begin{scope}[shift={(3.76,0)}]
\node at (0,1.78) {\textup{(i)}\enspace The disc lies in $V$};
\filldraw[fill=diskfill,draw=diskmer,line width=1.24pt]
  (0,0) ellipse [x radius=1.80cm,y radius=1.01cm];
\node at (0,0) {$V$};
\node at (-2.55,-.77) {$E$};
\draw[diskmer,line width=.55pt] (1.56,.505)--(2.08,.88)--(2.37,.88);
\node[right,diskmer] at (2.37,.88) {$C$};
\node at (0,-1.77) {$[C]\in\Z\mu,\quad q=0$};
\end{scope}
\begin{scope}[shift={(11.54,0)}]
\node at (0,1.78) {\textup{(ii)}\enspace The disc lies in $E$};
\filldraw[fill=diskfill,draw=diskink!78,line width=.6pt]
  (0,0) ellipse [x radius=2.23cm,y radius=1.08cm];
\filldraw[fill=white,draw=disklong,line width=1.24pt]
  (0,0) ellipse [x radius=1.24cm,y radius=.56cm];
\node at (0,0) {$E$};
\node at (-1.69,0) {$V$};
\node at (-2.55,-.77) {$E$};
\draw[disklong,line width=.55pt] (1.074,.28)--(2.14,.93)--(2.38,.93);
\node[right,disklong] at (2.38,.93) {$C$};
\node at (0,-1.77) {$[C]\in\Z\lambda,\quad p=0$};
\end{scope}
\end{tikzpicture}
\endgroup
\caption{Two possible sections by a half-plane with edge $L$.
The shaded part belongs to the solid torus $V$. In each picture
$C$ is an innermost curve of the section.}\label{discs}
\end{figure}

\smallskip
\noindent\emph{Why does every line close?}
Let $\mathcal P$ be the union of closed lines on $T$. Run the
flow with velocity $B/|B|^2$ so that $\beta$ takes the value one
on the velocity. All closed lines now have period $\int_C\beta$.
Thus $\mathcal P$ is closed, being the fixed point set of this
time map.

It is also open. Near a closed line use cylindrical coordinates
about $L$. By \eqref{rotation}, $B=B_R e_R+B_z e_z$ with
coefficients locally independent of the angle. In the half-plane
of the line we have
\[
            \pa_R(RB_R)+\pa_z(RB_z)=0 .
\]
Consequently the one-form
$\alpha=R(B_R\,\dd z-B_z\,\dd R)$ is closed on a small planar
annulus about the line. Its period is zero since it annihilates
the tangent to the line. Thus $\alpha=\dd h$ there, with
$\dd h\ne0$ after shrinking the annulus. Flow the circle for a
short time by $\nabla h/|\nabla h|^2$ in the plane. This foliates
a smaller annulus by level circles of $h$, all tangent to $B$.
Small rotations of this annulus stay in $D$ by compactness and
give closed lines by $[K,B]=0$. This fills a
neighbourhood in space, hence also one in $T$.

As $T$ is connected, $\mathcal P=T$. Counting turns over one
period gives the assertions about $\iota$.
\end{proof}

Suppose we see just one field line on a torus going round
as in Figure~\ref{winding}. What can we predict about a
measurement of the field in a ball far away from the torus?

\Needspace{13\baselineskip}
\begin{corollary}\label{dense}
Let $B$ be an exterior vacuum field and $T\subset D$ a magnetic
torus on which $B$ is nowhere zero. Suppose that one field line
on $T$ either never closes or closes with nonzero winding in
\emph{both} directions. Then every open ball in $D$ contains a
point at which
\[
          \cR(B)=\det\big(\nabla q,\nabla(Bq),\nabla(B(Bq))\big)
                 \ne0,\qquad q=|B|^2 .
\]
In other words, the set of such points is open and dense in $D$.
\end{corollary}
\begin{proof}
If the determinant vanished throughout some ball, the last
assertion of Theorem~\ref{rankrig} would give a ball on which
$B$ is weakly quasisymmetric. By Theorem~\ref{twist} our chosen
line would then close and one of its two winding numbers would
be zero. This contradicts either alternative. Openness follows
from continuity.
\end{proof}

In particular the corollary applies whenever the rotational
transform is defined and nonzero. Indeed, if the chosen line
closes, its winding numbers $a,b$ satisfy $b\ne0$ and
$a/b=\iota\ne0$ by \eqref{turns}. We do not assert that the determinant is
nonzero at a prescribed point, even on the torus.

In the next example we can compute the determinant directly.
A single nonzero value will rule out quasisymmetry without
our having to find a magnetic torus.

\section{A vacuum field to which the exterior theorem does not apply}\label{example}

\subsection{One point suffices}
Consider the field called QA2R in \Proj{} \cite{plasma},
\begin{equation}\label{qa}
 B=\frac{(-y,x,0)}{x^2+y^2}+\sum_{k=0}^{41}a_k\nabla V_k
          \qquad\text{on }D_*=\{x^2+y^2>0\}.
\end{equation}
The first term is locally $\nabla\ph$ in cylindrical coordinates.
The $V_k$ are single-valued harmonic functions of Dommaschk type
\cite{dom}. We give their normalisation and the 33 nonzero rational
coefficients in Appendix~\ref{data}. In particular $B$ is rational
and analytic on the connected set $D_*$.

Integrate $B^\flat$ round a horizontal circle centred on the
missing axis. The answer is $2\pi$ for every radius. Thus even
the decay required in Theorem~\ref{rigid} fails. Proposition~\ref{rankzero}
is still available.

\begin{theorem}\label{point}
At $x_*=(1,0,1/32)$ the field \eqref{qa} satisfies
\[
        0.194678178521<\cR(B)(x_*)<0.194678178522 .
\]
Consequently no nonempty open subset of $D_*$ admits a weak
quasisymmetry, or a strong one in either convention of
Section~\ref{setting}.
\end{theorem}
\begin{proof}
We give the calculation so that the reader interested only in
nonvanishing can do it with small integers. Write
$u=\log R$, $v=\ph$, $s=z-1/32$ near $x_*$. At the origin the
change from $(u,v,s)$ to $(x,y,z)$ has derivative the identity.
Let $P=v+\sum a_kV_k$ be the potential and write
$P=\sum_{i\ge0}u^iP_i(v,s)$. Since the metric is
$\e^{2u}(\dd u^2+\dd v^2)+\dd s^2$, harmonicity gives
\begin{equation}\label{rec}
 (i+2)(i+1)P_{i+2}
     =-\pa_v^2P_i-\sum_{h=0}^i\frac{2^h}{h!}\pa_s^2P_{i-h}.
\end{equation}
Thus only two polynomials need to be read from the data.
For $P_0$ take $v$ and the rows labelled $D$ in Table~\ref{coeff}.
For $P_1$ take the rows labelled $N$. By \eqref{cauchy} each such row contributes
\[
       a_k\,\operatorname{trig}_k(m_kv)\,
                         \frac{(s+1/32)^{l_k}}{l_k!}.
\]
Keep total degrees at most $4$ and $3$,
respectively. For instance, reducing modulo $11$, we get the
following arrays of coefficients of $v^as^b$, with row $a$ and
column $b$ starting at zero,
\begin{equation}\label{residues}
 P_0\ \longleftrightarrow\
 \begin{pmatrix}
 8&4&10&5&2\\10&9&7&5&\\1&9&7&&\\1&6&&&\\4&&&&
 \end{pmatrix},\qquad
 P_1\ \longleftrightarrow\
 \begin{pmatrix}
 1&9&2&4\\10&2&10&\\5&4&&\\8&&&
 \end{pmatrix}.
\end{equation}
All divisions here and below are by units modulo $11$.
Apply \eqref{rec} for $i=0,1,2$, retaining each $P_{i+2}$
through degree $2-i$. Starting with this fourth order Taylor polynomial of $P$,
apply
\[
       B(F)=\e^{-2u}(P_uF_u+P_vF_v)+P_sF_s
\]
three times, keeping degrees $3,2,1$ in $q,p,w$, respectively.
These truncations suffice since each application differentiates
once. The rows of linear coefficients give
\begin{equation}\label{matrix}
 M=\begin{pmatrix}\nabla q\\ \nabla p\\ \nabla w\end{pmatrix}_{x_*}
 \equiv\begin{pmatrix}4&0&6\\2&1&2\\8&8&2\end{pmatrix}
 \pmod {11},\qquad \det M\equiv3\pmod{11}.
\end{equation}
This already proves nonvanishing. With rational arithmetic the
same operations give
\[
 M\simeq\begin{pmatrix}
 -2.382410&-0.003227&0.142061\\
  0.194897&-0.007106&-0.750839\\
  1.521181&-0.061234&4.648349
 \end{pmatrix},\qquad
 \lfloor10^{12}\det M\rfloor=194678178521 .
\]
The two inequalities are obtained by cross multiplication before
rounding. Exact entries and a check are included in
\nom{anc/values.txt} and \nom{anc/check_all.py}.

Apply Proposition~\ref{rankzero}. For \eqref{sq}, first shrink
any proposed open set to a ball avoiding the zeros of $B$, possible
by analyticity, and use Proposition~\ref{strong}.
\end{proof}

\subsection{What about the two tori with small errors?}
The interest of this example is that the field strength is very
nearly independent of the toroidal Boozer angle $\ph_B$ on two
nested invariant tori. The calculations leading to
\nom{dommaschk_Q16_vacuum} in \Dsg{DommaschkKamQ16} report the
following bounds in the conventions of that project.
\begin{center}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}lcccc@{}}
\toprule
Torus & Transform & $\min |B|$ at least
 & $\max\big|\pa_{\ph_B}|B|\big|$ at most & Spectral error at most\\
\midrule
Inner $C$ & $-(85+\sqrt5)/361$ & $1.04259$ & $0.021$ & $0.0063|\iota_C|$\\
Outer $A$ & $-(19+\sqrt5)/89$  & $1.02656$ & $0.032$ & $0.0090|\iota_A|$\\
\bottomrule
\end{tabular}
\end{center}
The last column is for every finite set of the specified
off-axisymmetric half-lattice modes. The effective minor radii
were estimated at about $0.02$ and $0.037$ in the units of
Appendix~\ref{data}. We have not rebuilt these certificates.

There is no contradiction. The estimates concern tangential
variation on two surfaces. The three rows of \eqref{matrix}
involve derivatives in all directions, and we have made no claim
that $x_*$ lies on either surface. Even at $x_*$ one must take
care in interpreting the size of the determinant.

\subsection{A bound at a point}
Let $M$ now denote the matrix in \eqref{matrix} at any point
of a $C^3$ field. Write $r_0,r_1,r_2$ for its rows. For $v\in\R^3$
put $\mu(v)=\|Mv\|_\infty$ and $N=\sum_{i<j}|r_i|\,|r_j|$.
For the numerical comparisons we keep the scale of \eqref{qa}.

\begin{proposition}\label{quant}
We have $|\cR(B)|\,|v|\le N\mu(v)$. If $M$ is invertible, the
best lower bound on $\mu$ for unit vectors is
\[
      \mu_*=\left(\max_{\sigma\in\{-1,1\}^3}
                                      |M^{-1}\sigma|\right)^{-1}.
\]
For \eqref{qa} at $x_*$,
\begin{equation}\label{sharp}
                  0.012892288699<\mu_*<0.012892288700 .
\end{equation}
\end{proposition}
\begin{proof}
The columns $C_i$ of the adjugate are $r_{i+1}\times r_{i+2}$
with indices modulo three. Take norms in
$(\det M)v=\sum_i(r_i\cdot v)C_i$. For the sharp bound, maximise
$|M^{-1}y|$ on the unit cube. By convexity a vertex suffices, and
normalising $M^{-1}y$ there gives equality. At $x_*$ the three
pairwise inner products of the $C_i$ are positive. Hence the signs
may all be taken positive. Comparing $(\det M)^2$ with the squared
endpoints times $|C_0+C_1+C_2|^2$ gives \eqref{sharp}.
\end{proof}

At the same point $N\simeq17.31970804$ and $|\det M|/N\simeq
0.01124027$. Do either of these estimates force a large error in
one of the original three equations? Denote the errors by
\begin{equation}\label{residual}
         d=\dv\xi,\qquad E=B\times\xi+\nabla\psi,\qquad
         h=\xi(|B|).
\end{equation}
In fact all three can vanish at $x_*$. Take a constant unit vector
$\xi$ perpendicular to $\nabla|B|(x_*)$ and the linear function
$\psi(x)=-(B(x_*)\times\xi)\cdot x$. Here $B(x_*)\ne0$ since
$\nabla q(x_*)\ne0$. The determinant detects a compatibility
condition obtained by differentiating the equations. To bound
the errors themselves we need some room to differentiate.

\subsection{A sharp bound on a ball}\label{smallball}
\begin{proposition}\label{ball}
Let $B$ be a vacuum field near $x_0$, with $B(x_0)\ne0$ and
$M(x_0)$ invertible. There are constants $c,r_0>0$ depending on
$B$ near $x_0$ with the following property. On $U=B_r(x_0)$,
$0<r\le r_0$, take smooth $\xi,\psi$ with $|\xi(x_0)|=1$ and
$\operatorname{Lip}(\xi)\le L$. Then
\begin{equation}\label{bound}
 \max\{\|d\|_\infty,\|E\|_\infty,\|h\|_\infty\}
              \ge c\min\{r,(2L)^{-1}\}^2 ,
\end{equation}
where the second entry is omitted if $L=0$.
There is a fixed affine $\xi$ and a quadratic $\psi$ for which
the left hand side is $O(r^2)$. Thus the power is sharp for all
sufficiently large fixed $L$.
\end{proposition}
\begin{proof}
Choose $r_0\le1$ so that $B$ and $\det M$ are nonzero on the
closed ball. The calculation which gave \eqref{commute} now gives
$[\xi,B]=\curl E-d\,B$. Writing $T=(T_0,T_1,T_2)^t=M\xi$,
we obtain
\[
 \begin{aligned}
 T_0&=2|B|h,\\
 T_1&=B T_0+(\curl E)\cdot\nabla q-p\,d,\\
 T_2&=B T_1+(\curl E)\cdot\nabla p-w\,d.
 \end{aligned}
\]
Thus $\xi=M^{-1}T$ is a linear differential expression of order
at most two in the errors, with smooth coefficients depending
only on $B$. This is precisely where the power two enters.

Set $\rho=\min\{r,(2L)^{-1}\}$ with the same convention, and
$v=\xi(x_0)$. Take a smooth nonnegative bump $\chi$ of integral
one supported in the unit ball and put
$\chi_\rho(x)=\rho^{-3}\chi((x-x_0)/\rho)$. On its support
$v\cdot\xi\ge1/2$. In $\int\chi_\rho v\cdot M^{-1}T$ transfer
the derivatives of the errors to the smooth coefficients and
the bump. Since $\|D^k\chi_\rho\|_1=\rho^{-k}\|D^k\chi\|_1$,
\[
        \tfrac12\le\int\chi_\rho v\cdot\xi
        \le C\rho^{-2}\max\{\|d\|_\infty,\|E\|_\infty,\|h\|_\infty\}.
\]

For sharpness we kill the constant and linear terms of the
errors. Evaluate all derivatives below at $x_0$. Choose a unit
$v$ perpendicular to $\nabla q$ and $\nabla p$ and seek
$\xi=v+A(x-x_0)$. To have $[\xi,B]=0$ and
$\nabla(\xi q)=0$ at the centre we prescribe
\[
                 AB=(DB)v,\qquad A^t\nabla q=-D^2q\,v .
\]
These prescribe one column and one row in bases starting along
$B$ in the source and $\nabla q$ in the target. The common entry
agrees because $v\cdot\nabla p=0$. Adding a multiple of
$n\otimes n$, with $n$ a unit vector perpendicular to $B$ and
$\nabla q$, makes $\operatorname{tr}A=0$ without affecting either
equation. Thus $d=0$ and $h=O(r^2)$. Also
$\curl(B\times\xi)=0$ at the centre, so the affine Taylor
polynomial of $B\times\xi$ has symmetric derivative. Its negative
is the gradient of a quadratic $\psi$, giving $E=O(r^2)$.
\end{proof}

\Needspace{11\baselineskip}
\section{Why ask for both properties?}\label{scope}

We return to the question with which we began. There are two
different curves to follow. One is a solution of $\dot x=B(x)$.
The other is the path of a charged particle. Even in a very
strong magnetic field these curves can have quite different
destinations.

\subsection{What a magnetic surface confines}
Let $\Omega$ be the interior of a smooth solid torus. Suppose we
want a vacuum field in $\Omega$, smooth up to the boundary and
tangent there. How much freedom do we have? Precisely one number,
the circulation $\int_\gamma B^\flat$ on a generator of
$H_1(\Omega,\Z)$ \cite{roussel}. Indeed, take a closed one-form of
the desired period with dual vector field $A$. Set $B=A+\nabla f$,
where
\[
            \Delta f=-\dv A,\qquad
            \pa_\nu f=-A\cdot\nu\quad\text{on }\pa\Omega .
\]
The divergence theorem gives compatibility. Two such fields differ
by the gradient of a single-valued harmonic function with zero
normal derivative and hence coincide. Scaling a nonzero period
only changes the speed and possibly the orientation along the
same curves. To change the curves we must change the tube.

Boundary tangency keeps an interior field line from crossing
$\pa\Omega$. It gives no uniform separation from the edge.
This matters because electrons move rapidly along the field,
while their motion across it is largely a small gyration. Along
a line connecting a hot and a cold region, electrons leaving
the hot end carry more energy on average than those coming back.
Such lines can conduct heat very efficiently \cite{fitz}.

As we saw in Section~\ref{requirements}, two nested magnetic
tori suffice to trap the field lines between them. To estimate
how far a line in the hot core stays from the wall, suppose
we have a smooth first integral $s$ with $B(s)=0$,
$0\le s\le s_b$ and
$s^{-1}(s_b)=\pa\Omega$. A line starting at $s\le s_c<s_b$
then stays at least $(s_b-s_c)/\|\nabla s\|_\infty$ from the
boundary. Integrate $\nabla s$ along the segment to a nearest
boundary point. In the usual nested configuration the positive
levels are regular connected tori, the zero level is a smooth
circle, and the Hessian is positive on the normal planes to
that circle. Thus $\sqrt{s}$ is comparable to distance from it
nearby. If $B$ never vanishes, the circle is one closed field
line, the \emph{magnetic axis} \cite{bdm,pps}. The line $L$ in
Theorem~\ref{rigid} is instead the axis of a group of rotations.

For example $s=(R-R_0)^2+z^2$ gives nested tori for
$B=(C/R)e_\ph$, $C>0$, on $s\le a^2<R_0^2$. Every field
line is a circle. Could one use this particularly simple field?

\subsection{What happens to a particle}\label{particles}
Write $\mathcal B=|B|$, $b=B/\mathcal B$, and let $m,e$ be the
particle's mass and signed charge. In a static field, neglecting
collisions and electric fields, the leading guiding-centre
approximation gives
\[
        \mu=\frac{m v_\perp^2}{2\mathcal B},\qquad
        \mathcal E=\tfrac12 m v_\parallel^2+\mu\mathcal B,\qquad
        m\dot v_\parallel=-\mu\,b(\mathcal B).
\]
Here $v_\parallel$ is signed and $v_\perp$ is the perpendicular
speed. The magnetic moment $\mu$ is an adiabatic invariant when
the gyroradius $m v_\perp/(|e|\mathcal B)$ is small compared with
the length scale of variation of the field. The first order drift
of the centre of the gyration is \cite{littlejohn,jacobson}
\begin{equation}\label{drift}
          v_d=\frac{b\times(\mu\nabla\mathcal B+
                    m v_\parallel^2\nabla_b b)}{e\mathcal B}.
\end{equation}
For the circles above, both $\nabla\log\mathcal B$ and
$\nabla_b b$ equal $-e_R/R$. Thus the vertical drift is
\[
              \frac{m}{e\mathcal B R}
                         \left(v_\parallel^2+\tfrac12v_\perp^2\right).
\]
Sending a particle the other way round the circle does no good.
Positive ions drift up and electrons down. The resulting downward
electric field can add an outward drift $E\times B/\mathcal B^2$
for both signs of charge.

Now let the line wind round the tube as in the introduction.
The same vertical displacement can then carry a particle towards
the edge on one part of its trip and towards the centre on another.

But a particle can reach a point where $\mu\mathcal B=\mathcal E$
and turn back. The drift in \eqref{drift} is even in $v_\parallel$,
so it adds on the return trip. Here is where the symmetry helps.
Suppose \eqref{weak} holds near the trip with $\psi=\psi(s)$
and $\psi'(s)\ne0$. Along the unperturbed path
$\dot X=v_\parallel b$, we claim that
\begin{equation}\label{bounce}
      e\,\psi'(s)\,v_d\cdot\nabla s
         =-m\frac{\dd}{\dd t}\big(v_\parallel\,b\cdot\xi\big).
\end{equation}
\begin{proof}
By \eqref{commute} and $\xi(\mathcal B)=0$, $[\xi,b]=0$.
Therefore $b(b\cdot\xi)=(\nabla_b b)\cdot\xi$, since
$b\cdot\nabla_b\xi=b\cdot\nabla_\xi b=0$. The right side of
\eqref{bounce} is
$\mu b(\mathcal B)(b\cdot\xi)-m v_\parallel^2(\nabla_b b)\cdot\xi$.
Dotting \eqref{drift} with $e\nabla\psi=-eB\times\xi$ gives
the same expression.
\end{proof}
Here are the two terms of the momentum mentioned in the
introduction. The left hand side of \eqref{bounce} is the rate
of change of $e\psi$ due to the drift. The other term is
$m v_\parallel b\cdot\xi$, evaluated along the unperturbed
motion. It vanishes at both turning points. Since $\psi'(s)$
is constant and nonzero along that motion, integration between
two consecutive simple turning points gives zero first order
change in $s$. Equivalently the time average uses the weight
$\dd\ell/|v_\parallel|$ in arclength, integrable at simple turns
\cite{rhb,approx,hall,cary}. This argument needs symmetry along
the trip and the transversality $\psi'(s)\ne0$. For the obstruction
we allowed symmetry on any ball and even a constant $\psi$.

\subsection{What remains possible}
There are two places where extending a vacuum calculation to a
device calls for care.

First, the harmonic field constructed by the Neumann problem need
not extend to a decaying vacuum field outside the tube. A surrounding
current layer can separate the two vacuum regions \cite{gerner}.
Also a condition on one magnetic surface alone does not supply
the three-dimensional identity \eqref{rank}. The existence of
nested surfaces \cite{seng} and the small symmetry errors achieved
in \cite{lp,coils} are quite compatible with our results.
Different measures of approximate symmetry control different
quantities \cite{measures}. Minimising the drift of trapped
particles directly, including by quasi-isodynamic designs
\cite{cary,qi}, is another possibility.

Second, after introducing the plasma the field changes. Even in
static ideal magnetohydrodynamics with scalar pressure $P$ we need
\[
 B_{\rm tot}=B_{\rm coils}+B_{\rm plasma},\qquad
 \mu_0J=\curl B_{\rm tot},\qquad J\times B_{\rm tot}=\nabla P,
 \qquad \dv B_{\rm tot}=0 .
\]
Thus $B_{\rm tot}(P)=0$ but, where $\nabla P\ne0$, the field
is no longer curl-free. A small \emph{net} toroidal current does
not change that fact. A pressure gradient can itself drive a
current which changes the winding \cite{bootstrap}. The exterior
theorem constrains the applied field alone.

This distinction is important for the design questions in
\cite{contracts}. At the operating pressure one has to determine
the equilibrium, the fate of its magnetic surfaces and islands
\cite{hudson}, and the energy of perturbations including boundary
motions \cite{bernstein}. For the particles one must estimate
collisional transport \cite{nemov,w7x}, turbulent losses and the
escape of fast helium nuclei before they give up their energy.
A thermal energy balance counts only the deposited fraction,
\[
 \frac{\dd W_{\rm th}}{\dd t}
   =P_{\alpha,{\rm dep}}+P_{{\rm aux},{\rm abs}}+P_{\rm other}
                               -P_{\rm rad}-P_{\rm transport}.
\]
The density, temperature and energy confinement time all enter
the gain calculation \cite{lawson}. Heat and helium ash also have
to leave in a controlled fashion. Islands undesirable in the core
can guide the exhaust to targets at the edge \cite{jakubowski,qi}.
Finally the same coils must meet constraints on separation,
curvature, forces and tolerances \cite{coils,wiedman,conlin,forces}.
Our determinant yields no bound on any of these losses or on the
accuracy attainable on a specified magnetic surface.

\clearpage
\appendix
\section{The calculation for translations in a plane}\label{computation}

\begin{proof}[Proof of \eqref{orders} in Lemma~\ref{plane}]
Put $u=z+\ii R$, $v=z-\ii R$. At $(R,z)=(\ii,1)$ these are
$0,2$, respectively. Since $S=uv$ and $E$ is homogeneous, $b$
is the multiplicity of the factor $u$ in $E$. The leading
monomials near $u=0$, $v=2$, are
\[
  f=A u^{-m/2}v^{-1/2}(1+O(u)),\qquad
  g=C u^{-m/2-j+b}v^{-1/2-b}(1+O(u)),
             \qquad AC\ne0 .
\]
One may choose local branches away from $uv=0$. All the quotients
whose limits we take below are rational.

Here is the whole differentiation rule. If $F$ and $G$ start with
monomials with exponent pairs $(a,d)$ and $(a',d')$, respectively,
then
\begin{equation}\label{product}
 \nabla F\cdot\nabla G=2(F_uG_v+F_vG_u)
        =\frac{FG}{uv}\big(2(ad'+da')+O(u)\big).
\end{equation}
It follows that the exponent pairs for $q,p,w$ are
\[
 \begin{array}{c|rr}
 &u&v\\ \hline
 q&-m-1&-2\\
 p&-3m/2-2&-7/2\\
 w&-2m-3&-5
 \end{array}
\]
The leading coefficients in the three successive products,
relative to $FG/(uv)$, are $m,3m+1,5m+2$, all nonzero.

Let a dot denote variation of $f$ in the direction $g$. For
$F=q,p,w$ put $T_F=\lim_{u\to0}f\dot F/(gF)$ at $v=2$.
In \eqref{column} use $u\pa_u,v\pa_v$ instead of
$\pa_R,\pa_z$, divide each row by its function and multiply
the last column by $f/g$. The first two columns tend to the
two columns of the table. They are independent, and each has
zero second difference. Hence
\begin{equation}\label{second}
                         T_q-2T_p+T_w=0.
\end{equation}

To evaluate the last column set $a=j+(m-1)b$. Replacing an
undifferentiated monomial by its variation shifts the exponent
pair by $(b-j,-b)$. In the product $\nabla f\cdot\nabla F$,
the two contributions are obtained by shifting the pair of $f$
and that of $F$, in turn. More explicitly, if the exponents of
$F$ are $(h,k)$, the first shift increases the coefficient in
\eqref{product} by $2((b-j)k-bh)$, and the second increases it
by $a$. The latter product carries the additional factor $T_F$.
Starting with $T_f=1$, this proves existence of the limits and
gives
\begin{equation}\label{numbers}
\begin{aligned}
 m(T_q-2)&=2a,\\
 (3m+1)(T_p-T_q-1)&=a(2+T_q)+2j,\\
 (5m+2)(T_w-T_p-1)&=a(3+T_p)+4j .
\end{aligned}
\end{equation}
Here a zero leading coefficient is allowed in a variation.
Terms with an extra power of $u$ remain one order higher in
\eqref{product}. Substitution gives
\[
 T_q-2T_p+T_w=
 \frac{2(m+a)}{m(3m+1)(5m+2)}
                \big(a^2-(m+1)a+mj\big).
\]
The prefactor is positive. Expanding the last factor with
$a=j+(m-1)b$ gives \eqref{orders} by \eqref{second}.
\end{proof}

\Needspace{25\baselineskip}
\section{The data for the example}\label{data}
In the units $R_0=B_0=1$, the functions in \eqref{qa} are
\[
    V_k=\operatorname{trig}_k(m_k\ph) F_k(R,z),\qquad
    F_k=D_{m_k,l_k}\quad\text{or}\quad N_{m_k,l_k}.
\]
Both $D_{m,l}$ and $N_{m,l}$ are polynomials in $z$ of degree
at most $l$ satisfying
\begin{equation}\label{cauchy}
 \begin{gathered}
 F_{RR}+R^{-1}F_R-m^2R^{-2}F+F_{zz}=0,\qquad R>0,\\
 (F,F_R)|_{R=1}=
  \begin{cases}
   (z^l/l!,0)&\text{for }D_{m,l},\\
   (0,z^l/l!)&\text{for }N_{m,l}.
  \end{cases}
 \end{gathered}
\end{equation}
These data fix our convention for the functions of \cite{dom}. For instance,
$D_{0,1}=z$ and $N_{2,0}=(R^2-R^{-2})/4$.

To see existence and uniqueness, expand
$F(\e^u,z)=\sum_{j=0}^l f_j(u)z^j/j!$. With $f_{l+1}=f_{l+2}=0$,
solve from the top down,
\[
                  f_j''-m^2f_j=-\e^{2u} f_{j+2},
                   \qquad j=l,l-1,\ldots,0.
\]
These initial value problems on the real line give finite sums
of $cR^p(\log R)^i z^j$ with rational $c$ and integral $p$.
For the nonzero rows of Table~\ref{coeff} no logarithms occur.
Indeed the powers in the right hand side at successive steps
are of the form $\pm m+2h$ with $1\le h\le\lfloor l/2\rfloor$.
For $m>0$ each active row has $l<2m$, so none is resonant with
$\pm m$. For $m=0$ only $D_{0,1}$ is active. In particular
$p\equiv m\pmod2$, and
$\e^{\ii m\ph}=(x+\ii y)^m R^{-m}$ proves rationality on $D_*$.

In the data file the pairs $D,N$ occur first for $m=0$ and
$l=1,3,5$ with constant angular factor, then for $m=2,4,6$,
each with $l=0,\ldots,5$ and factor sine for even $l$, cosine
for odd $l$. Table~\ref{coeff} omits the zero coefficients.

\begin{table}[!htb]
\setlength{\belowcaptionskip}{4pt}
\centering
\caption{The nonzero coefficients in \eqref{qa}. The index $k$ starts at zero.}\label{coeff}
\footnotesize
\renewcommand{\arraystretch}{1.01}
\setlength{\tabcolsep}{2.5pt}
\begin{tabular*}{.464\textwidth}[t]{@{\extracolsep{\fill}}rlr@{}}
\toprule
$k$&$V_k$&$a_k$\\
\midrule
0 & $D_{0,1}$ & $-239435599/10000000000$\\
\addlinespace[3pt]
6 & $\sin(2\ph)\,D_{2,0}$ & $199352111/10000000000$\\
7 & $\sin(2\ph)\,N_{2,0}$ & $-565739373/10000000000$\\
8 & $\cos(2\ph)\,D_{2,1}$ & $-64051279/1000000000$\\
9 & $\cos(2\ph)\,N_{2,1}$ & $4410036771/10000000000$\\
10 & $\sin(2\ph)\,D_{2,2}$ & $-3237846953/10000000000$\\
11 & $\sin(2\ph)\,N_{2,2}$ & $-1286529877/156250000$\\
12 & $\cos(2\ph)\,D_{2,3}$ & $-41372400157/10000000000$\\
13 & $\cos(2\ph)\,N_{2,3}$ & $902402903183/10000000000$\\
\addlinespace[3pt]
18 & $\sin(4\ph)\,D_{4,0}$ & $-2219489/2000000000$\\
19 & $\sin(4\ph)\,N_{4,0}$ & $6978069/2500000000$\\
20 & $\cos(4\ph)\,D_{4,1}$ & $42177357/10000000000$\\
21 & $\cos(4\ph)\,N_{4,1}$ & $-5538220603/10000000000$\\
22 & $\sin(4\ph)\,D_{4,2}$ & $6330042051/10000000000$\\
23 & $\sin(4\ph)\,N_{4,2}$ & $-8543801147/2500000000$\\
24 & $\cos(4\ph)\,D_{4,3}$ & $-3052808923/1000000000$\\
25 & $\cos(4\ph)\,N_{4,3}$ & $2041841420619/10000000000$\\
\bottomrule
\end{tabular*}\hfill
\begin{tabular*}{.464\textwidth}[t]{@{\extracolsep{\fill}}rlr@{}}
\toprule
$k$&$V_k$&$a_k$\\
\midrule
26 & $\sin(4\ph)\,D_{4,4}$ & $-1199444635423/10000000000$\\
27 & $\sin(4\ph)\,N_{4,4}$ & $12009612511883/5000000000$\\
28 & $\cos(4\ph)\,D_{4,5}$ & $4065874797181/2000000000$\\
29 & $\cos(4\ph)\,N_{4,5}$ & $7988650362879/1000000000$\\
\addlinespace[6pt]
30 & $\sin(6\ph)\,D_{6,0}$ & $202167/2000000000$\\
31 & $\sin(6\ph)\,N_{6,0}$ & $8410341/2000000000$\\
32 & $\cos(6\ph)\,D_{6,1}$ & $528099/125000000$\\
33 & $\cos(6\ph)\,N_{6,1}$ & $81085791/1250000000$\\
34 & $\sin(6\ph)\,D_{6,2}$ & $-350247441/5000000000$\\
35 & $\sin(6\ph)\,N_{6,2}$ & $-37916263571/10000000000$\\
36 & $\cos(6\ph)\,D_{6,3}$ & $-30981566187/10000000000$\\
37 & $\cos(6\ph)\,N_{6,3}$ & $837574705663/10000000000$\\
38 & $\sin(6\ph)\,D_{6,4}$ & $58965463131/10000000000$\\
39 & $\sin(6\ph)\,N_{6,4}$ & $36480926017771/10000000000$\\
40 & $\cos(6\ph)\,D_{6,5}$ & $4645856651629/5000000000$\\
41 & $\cos(6\ph)\,N_{6,5}$ & $-319413875352841/10000000000$\\
&&\\
\bottomrule
\end{tabular*}
\end{table}

\section{The formal proofs and the arithmetic checks}\label{formal}

The proofs on paper and in Lean differ in two significant ways.
The calculation identifying translations takes place at a real
pole in Lean. The formal proof of Theorem~\ref{twist} works in a
parametrisation of the torus and does not use Sard's theorem.
We describe the differences explicitly so that the scope of each
assertion is clear.

All links in this appendix refer to the tag
\href{https://github.com/siddhartha-gadgil/PlasmaLean/tree/exterior-rigidity-paper}{\nom{exterior-rigidity-paper}}
(commit \nom{a8cd1bb2}) of \Proj{} \cite{plasma}. The project uses Lean~4 \cite{lean},
Mathlib \cite{mathlib} and TauCeti \cite{tau}, in particular for
analyticity of harmonic functions. Module names below are links
to the sources.

\Needspace{19\baselineskip}
\subsection{Field lines on an embedded torus}\label{formaltorus}
Theorem~\ref{twist} is \nom{MagneticTorus.torus_classification}
in \Fld{ExteriorTorusTheorem}. Under the hypotheses of
Theorem~\ref{rigid} it is
\nom{VacuumField.exterior_torus_lines_classified} in
\Fld{ExteriorTorusPaper}, and
\nom{VacuumField.rank_torus_lines_classified} derives the rotation
from Theorem~\ref{rankrig} instead. The two alternatives of
Corollary~\ref{dense} are \nom{VacuumField.rank_dense_of_never_closes}
and \nom{VacuumField.rank_dense_of_mixed_class}. In the second the
line may return after several circuits.

The embedding of $\overline{\mathbb D}\times S^1$ is
\nom{SolidTorusMap} in \Fld{ExteriorSolidTorus}, read through
the covering $\C\times\R$. It is a $C^2$ map, $1$-periodic in
the second variable, injective on $\overline{\mathbb D}\times\R$
up to the period and an immersion there. Its restriction to the
boundary parametrises $T$. TauCeti \cite{tau} supplies the
homology of the solid torus, its exterior and $T$, and the
classes $\mu,\lambda$ of \eqref{cycles}. Tangency of $B$ to $T$
means that $B$ lies in the span of the two partial derivatives of
this parametrisation (\nom{SolidTorusMap.magneticTorus}).

The formal proof differs from Section~\ref{geometry} in three
places.
\begin{itemize}
\item Every line closes by an argument on the parameter plane
$\R^2$ of $T$. The forms $\beta$ and $(B\times K)^\flat$ pull back
to exact forms there. A line through a maximum of the height
$a\cdot(x-c)$ returns, the return sets are open, and all lines
share one period (\Fld{TorusFlow}, \Fld{ExteriorOrbitPeriod},
\nom{MagTorus.closed_field_lines} in \Fld{ExteriorFieldLines}).
\item The innermost line is one minimising the largest height
along it, \nom{MagneticTorus.exists_innermost} in
\Fld{ExteriorInnermost}, rather than a circle of a regular
section. Its disc comes from TauCeti's Schoenflies theorem and lies
in $V$ or in $E$ (\nom{SolidTorusMap.disc_cases} in
\Fld{ExteriorTorusClass}). Primitivity of the class is
\nom{TorusFlow.primitive_class} in \Fld{ExteriorPrimitive}.
\item When $V\subset D$, Stokes' theorem is replaced by the
invariance of a primitive of $\beta$ under the meridian,
\nom{SolidTorusMap.primitive_add_int_meridian} in
\Fld{ExteriorMeridian}.
\end{itemize}
The rotational transform \eqref{turns} is \nom{HasTransform}, and
\nom{hasTransform_iff_of_periodic} in \Fld{ExteriorWinding}
evaluates it on a closed line.

\subsection{A prescribed angle}\label{formalangle}
The earlier theorem \nom{VacuumField.exterior_iota_zero_about} in
\Fld{ExteriorRigidityFull} allows a noninjective parametrisation
and requires a particular choice of angles.

Choose a straight line and use cylindrical coordinates
$(R,\ph,z)$ about it. This line is prescribed independently of
the symmetry axis $L$. In this paragraph angles are in radians.
Choose a continuous mark $m(\ph)$ in each half-plane, using the
coordinate $R+\ii z$. Suppose a continuous map
$F\colon(\R/2\pi\Z)^2\to D$ avoids the line and the marks, and
\[
 \ph(F(\theta,\ph))=\ph,\qquad
 \arg(R+\ii z-m(\ph))\big|_{F(\theta,\ph)}
               =\theta+h(\theta,\ph)\pmod{2\pi}
\]
for a continuous real function $h$ on the parameter torus.
Assume that for each starting point the path
$F(\theta+\iota t,\ph+t)$ is differentiable with velocity a
multiple of $B$ for all $t\in\R$. The angle condition forces
that velocity to be nonzero. Boundedness of $h$ gives the limiting
slope $\iota$.

\begin{proposition}\label{marked}
Under \eqref{rotation} the slope in this description is zero.
\end{proposition}
\begin{proof}
Take the prescribed line vertical. Every path visits every
cylindrical angle, so it cannot lie in a vertical plane. Along
the path $B(\ph)\ne0$ and the velocity equals $B/B(\ph)$.
If it met $L$, uniqueness would keep it in $L$, which itself
lies in a vertical plane. It therefore lies in a nonvertical plane through $L$.
In particular $L$ is not vertical. After a horizontal rotation
write $L$ as $y=y_0$, $z=b_0+b_1x$. The planes have equations
\[
                   z=b_0+b_1x+\lambda(y-y_0).
\]
No point of the image has $y=y_0$, since it would belong to $L$.
By connectedness and a possible half-turn we have $y>y_0$.
Thus $\lambda$ is continuous on the compact image and constant
along each path.

Choose a path maximising $\lambda$. It can never pass directly
below a mark. Otherwise the degree-one angle map on that section
would also give a point directly above the mark, with the same
$x,y$ and larger $z$. This contradicts maximality. The angle of
the chosen path about the marks therefore omits one direction,
so its continuous real lift is bounded. Its slope must be zero.
\end{proof}

The conditions on $F$ and on the lift are \nom{FieldTorus} and
\nom{PoloidalAngle} in
\Plink{PlasmaLean/Theory/Contract/StellaratorContract.lean}{StellaratorContract}.
They form \nom{IotaOnTorus}. See \nom{IotaOnTorus.tendsto} for
the limit, \Fld{ExteriorLine} for a change of axis, and
\nom{PoleJet.iota_eq_zero_of_rotation} in \Fld{ExteriorTorus}
for the geometric argument. The corresponding density result is
\nom{VacuumField.rank_dense_about}.

\subsection{The exterior theorem}
The field in
\Plink{PlasmaLean/Kernel/Vacuum.lean}{VacuumField} is defined
on ambient space, with the hypotheses imposed on $D$. On an open
set one can extend the field arbitrarily outside it for this
purpose. The nonempty preconnected domain is connected.
Nontriviality is equivalent to being nonzero at points of
arbitrarily large norm by analyticity
(\nom{VacuumField.exists_far_ne_iff} in \Fld{ExteriorLine}).
In \Fld{WeakQuasisymmetry}, \nom{WeakQS} asks for differentiability
of the generator, flux and norm and nonvanishing of the generator.
The extra $C^2$ assumption on the flux is made where needed.

\begin{itemize}
\item Proposition~\ref{currents} follows from
\nom{vacuumField_biotSavart_density} and
\nom{biotSavartMeasure_decay} in \Fld{CurrentMeasure}.
The identity and continuation of Proposition~\ref{rankzero} are
\nom{WeakQS.rankForm_eq_zero} in \Fld{QSRankIdentity} and
\nom{VacuumField.rankForm_eq_zero_of_weakQS} in \Fld{QSContinuation}.
For Proposition~\ref{strong}, normalisation and the usual strong
condition see \Fld{StrongToWeak}, \Fld{StrongNormalize} and
\Fld{UsualStrong}.
\item Theorems~\ref{rigid} and~\ref{rankrig}, as stated, are
\nom{VacuumField.exterior_rigidity_unit} and
\nom{VacuumField.rank_theorem} in \Fld{ExteriorPaper}. They rest on
\nom{VacuumField.exterior_rigidity_of_exists_ne},
\nom{VacuumField.rank_rigidity} and
\nom{VacuumField.exists_ball_weakQS_of_rank} in
\Fld{ExteriorRigidityFull}. Expansion, change of origin and
induction are in \Fld{ExteriorExpansion}, \Fld{ExteriorTranslate}
and \Fld{ExteriorInduction}.
\item The calculation on the conic uses
\nom{NullCone.fourteen} and \nom{NullCone.odeW_eq_zero} in
\Fld{BinaryForms}. The multiplicity and axis arguments are
\nom{NullCone.rootMultiplicity_eq} and \nom{NullCone.exists_axis}
in \Fld{LeadingAxis}. The proof with the regular functions
in \eqref{regular} is independent of those calculations.
\end{itemize}

\subsection{How Lean recognises a translation}\label{formalproof}
The Lean counterpart of Lemma~\ref{plane},
\nom{Modes.modes}, treats a nonzero angular mode
$\e^{\ii k\ph}$, $k\ge1$, of a harmonic numerator of degree
$\ell+j$. The conclusion is $j=k=1$. After clearing denominators
the proof tests two coefficients at a real pole. Up to nonzero
factors the first is
\[
 (2\ell+2j+2-\ell k)
 \big((2j-1-\ell(k-1))^2+\ell(\ell+2)(k-1)-1\big).
\]
The second factor is $4j(j-1)$ for $k=1$ and positive for $k\ge2$.
When the first factor vanishes the next coefficient is nonzero.
The polynomial identities are verified by interpolation with
proved degree bounds \cite[Lemma~2.1]{alon}, allowing arbitrary
$\ell,j,k$.

The default build leaves the pole calculation as a hypothesis
in \nom{Modes.modes_of_poleTest} and
\nom{VacuumField.exterior_rigidity_of_poleTest}. The separate
build of \Fld{ExteriorRigidityFull} discharges it using
\Fld{PoleJetCore}. See also \Fld{ModesLemma}, \Fld{ExteriorLink}
and \Fld{PoleModesCore}.

\subsection{Checking the field and checking the number}
The calculation in \Dsg{DommaschkQA2RRank} proves
\nom{rank_interval}, \nom{no_QA2R_patch} and
\nom{no_QA2R_strong_patch}, and the pointwise constants
\nom{sharp_value} and \nom{sharp_interval}. The result for the
usual strong condition, \nom{no_QA2R_usual_strong_patch}, and the
remaining constants are in \Dsg{DommaschkQA2RConstants}. The
adjugate estimate is \nom{QSRank.abs_rankForm_mul_norm_le_max} in
\Fld{QSRankIdentity}. The general formula of
Proposition~\ref{quant} is \nom{RankJet.isLeast_muOf_general} in
\Fld{RankSharpGeneral}. Proposition~\ref{ball} is
\nom{QSRank.uniform_ball_estimate_min} in \Fld{QSBallScaling},
built on \nom{VacuumField.ball_estimate} in \Fld{QSBallEstimate}.
The formal statement needs only a $C^1$ pair. Its sharpness is
\nom{QSRank.sharp_ball} in \Fld{QSBallSharp}.

The formal calculation uses $3+9+27+81=120$ ordered Cartesian
values of the field and its derivatives through order three.
The table produced by
\Plink{scripts/dommaschk_qa/emit_rank_table.py}{emit_rank_table.py}
is checked against the derivative expressions using \Fld{RankJet}
in nine modules \nom{DommaschkQA2RRankCheck}$ij$, $0\le i,j\le2$.
These, the constants module, \Fld{ExteriorPaper} and
\Fld{ExteriorTorusPaper} require separate builds.

To identify the field, \Dsg{DommaschkQA2RPaper} proves
\nom{DommaschkQA2R.field_eq_paper} for the Cartesian field of
\Dsg{DommaschkQA2R} on $D_*$. Its angular terms have integral
frequencies. The rational vector in \eqref{qa} gives the gradient
of the angle where a branch is defined, and makes sense across
the cut. The 42 records of \Dsg{DommaschkQA2RPaperData} are
compared with Appendix~\ref{data} in \Dsg{DommaschkQA2RAppendix}.
There \nom{layout_eq}, \nom{radial_pde}, \nom{cauchy_value} and
\nom{cauchy_deriv} check the layout, equation and initial values.
The declaration \nom{recurrence_unique} proves uniqueness for
the coefficient families $f_j$. Passing from a polynomial to
this family is done on paper. See \nom{paperA_eq_table1} and
\nom{table1_labels} for the coefficients and labels.

\subsection{Reproduction and limits of the checks}
The accompanying data originate in
\Plink{scripts/dommaschk_qa/results/20261031T092522Z/candidate.json}{candidate.json}
at revision \nom{89f957a1}. The file \nom{anc/qa2r_field.txt}
records its digest. Transcribing external data, matching the printed
table to them and passing from equality on the open domain to
equality of derivatives are separate from the formal certificates.
The two tori quoted in Section~\ref{example} have their own
certificates.

Run \nom{python3 -B anc/check_all.py} in the source directory
to check both coefficient arrays, the table and four calculations of
\eqref{matrix}. The option \nom{--symbolic} adds the symbolic
checks in Section~\ref{multipoles} and Appendix~\ref{computation}
and a check of the affine construction of Proposition~\ref{ball}.
These scripts are independent of Lean.

The project reports axiom checks with Lean 4.36.0 in
\Plink{scripts/check_axioms.lean}{check_axioms.lean} and
\Plink{scripts/check_axioms_heavy.lean}{check_axioms_heavy.lean},
using only \nom{propext}, \nom{Classical.choice} and
\nom{Quot.sound}. An axiom list alone cannot detect a build
with \nom{debug.skipKernelTC} enabled. A source build with kernel
checking enabled is the appropriate test. We have not separately
audited the tactics or metaprograms. The physical discussion is
outside the formalisation.

\Needspace{12\baselineskip}
\section*{How we arrived at the proof and the use of artificial intelligence}

The second author (VP) was trying to construct a quasisymmetric
vacuum field with nonzero rotational transform. His hope was
that the coils could provide the winding without a large current
in the plasma. A good deal of the argument which eventually ruled
out this construction was proposed and worked out by OpenAI's
ChatGPT (Astra 6.3 max) in discussions with him.

Why did complex geometry enter a question about coils? Locally the
field is the gradient of a harmonic function. Globally we have a
harmonic one-form, and the boundary of a solid torus is itself a
Riemann surface. VP suggested several times that one might try a
connection on a line bundle, a complexification of the domain, or
a K\"ahler metric on a suitable compactification of its product
with $\R$. Part of the motivation was to avoid yet another
expansion about a magnetic axis.

VP had in mind writing the coil integrals as contour integrals.
In December ChatGPT suggested studying periods in a family of
algebraic curves. VP asked it to pursue this suggestion. A
many-valued period led us to ask what would continue along every
path. A polynomial identity involving just the field would do
so. For localised currents there was a particularly convenient
place to continue it, namely to infinity through the real vacuum.
We had used points on the complex conic to manufacture harmonic
functions. Now the same conic appeared in the denominators, and
restricting a given harmonic polynomial to it determined an axis.
We did end up making an expansion after all, at the other end of
the problem!

The passage to infinity, the multiplicity argument and the
analysis of the first term breaking the symmetry were developed
by ChatGPT in response to these discussions. The winding arguments
and the computation for QA2R also arose in work with ChatGPT.
The present revision with ChatGPT (OpenAI's GPT-6, using Codex)
includes the regularisation in Section~\ref{weights}, the choice
of origin in Section~\ref{origin} and the argument that all the
lines in Theorem~\ref{twist} close.

The first author (SG) developed the formalisation in \Proj{}
with extensive use of Anthropic's Claude (Opus 5.5). Claude is
credited as a coauthor in the commits adding
\href{https://github.com/siddhartha-gadgil/PlasmaLean/commit/9b557e6d07e96c84c33f4fff1961a2ed7b81ad83}{orthogonality to the exterior theorem}
and proving
\href{https://github.com/siddhartha-gadgil/PlasmaLean/commit/da750e9b31463eb951c6da3f48b148904f299014}{the identification of the QA2R field}.
The formalisation required substantial further mathematics.
The calculation at a single real pole in
Appendix~\ref{formalproof} is a particularly nice example.

Claude wrote the initial draft, which we revised with ChatGPT.
We found that the difficulty in revising AI-generated proofs
was often one of proportion.
Several lines might be devoted to a differentiation while the
reason for differentiating in the first place was left to the
reader. We take responsibility for the statements and arguments
in this paper and for any errors that may remain.

\microtypesetup{expansion=false}
\renewcommand{\bibliofont}{\footnotesize\setlength{\baselineskip}{10.6pt}\raggedright}


\begin{thebibliography}{99}
\bibitem{alon}
N.~Alon, \href{https://web.math.princeton.edu/~nalon/PDFS/null2.pdf}{Combinatorial Nullstellensatz},
Combin. Probab. Comput. \textbf{8} (1999), 7--29.
\bibitem{abr}
S.~Axler, P.~Bourdon and W.~Ramey,
\href{https://doi.org/10.1007/978-1-4757-8137-3}{\emph{Harmonic Function Theory}}, 2nd ed., Graduate Texts in Mathematics
137, Springer, New York, 2001.
\bibitem{w7x}
C.~D. Beidler et al.,
\href{https://doi.org/10.1038/s41586-021-03687-w}{Demonstration of reduced neoclassical energy transport in Wendelstein 7-X},
Nature \textbf{596} (2021), 221--226.
\bibitem{bernstein}
I.~B. Bernstein, E.~A. Frieman, M.~D. Kruskal and R.~M. Kulsrud,
\href{https://doi.org/10.1098/rspa.1958.0023}{An energy principle for hydromagnetic stability problems},
Proc. Roy. Soc. London Ser. A \textbf{244} (1958), 17--40.
\bibitem{boozer81}
A.~H. Boozer, \href{https://doi.org/10.1063/1.863297}{Plasma equilibrium with rational magnetic surfaces},
Phys. Fluids \textbf{24} (1981), 1999.
\bibitem{boozer}
A.~H. Boozer, \href{https://doi.org/10.1063/1.864166}{Transport and isomorphic equilibria}, Phys. Fluids
\textbf{26} (1983), 496--499.
\bibitem{bdm}
J.~W. Burby, N.~Duignan and J.~D. Meiss,
\href{https://doi.org/10.1063/5.0049361}{Integrability, normal forms, and magnetic axis coordinates},
J. Math. Phys. \textbf{62} (2021), 122901.
\bibitem{bkm}
J.~W. Burby, N.~Kallinikos and R.~S. MacKay,
\href{https://doi.org/10.1063/1.5142487}{Some mathematics for quasi-symmetry},
J. Math. Phys. \textbf{61} (2020), 093503.
\bibitem{approx}
J.~W. Burby, N.~Kallinikos and R.~S. MacKay,
\href{https://doi.org/10.1088/1751-8121/abe58a}{Approximate symmetries of guiding-centre motion},
J. Phys. A \textbf{54} (2021), 125202.
\bibitem{admiss}
J.~W. Burby, N.~Kallinikos, R.~S. MacKay, D.~Perrella and D.~Pfefferl\'e,
\href{https://doi.org/10.1017/S0022377824001478}{Characterization of admissible quasisymmetries},
J. Plasma Phys. \textbf{91} (2025), E33.
\bibitem{cary}
J.~R. Cary and S.~G. Shasharina,
\href{https://doi.org/10.1103/PhysRevLett.78.674}{Helical plasma confinement devices with good confinement properties},
Phys. Rev. Lett. \textbf{78} (1997), 674--677.
\bibitem{conlin}
R.~Conlin, P.~Kim, D.~W. Dudt, D.~Panici and E.~Kolemen,
\href{https://doi.org/10.1017/S0022377824000655}{Stellarator optimization with constraints},
J. Plasma Phys. \textbf{90} (2024), 905900501.
\bibitem{cdg}
P.~Constantin, T.~D. Drivas and D.~Ginsberg,
\href{https://doi.org/10.1017/S0022377820001610}{On quasisymmetric plasma equilibria sustained by small force},
J. Plasma Phys. \textbf{87} (2021), 905870111.
\bibitem{dzw}
X.~Dai, H.~Zhang and T.~Wu, Local nonlinear rigidity of quasi-axisymmetric
magnetohydrostatic equilibria near a circular axis,
\href{https://arxiv.org/abs/2612.03976}{arXiv:2612.03976} (2026).
\bibitem{dennis}
M.~R. Dennis, \href{https://doi.org/10.1088/0305-4470/37/40/011}{Canonical representation of spherical functions:
Sylvester's theorem, Maxwell's multipoles and Majorana's sphere},
J. Phys. A \textbf{37} (2004), 9487--9500.
\bibitem{dom}
W.~Dommaschk, \href{https://doi.org/10.1016/0010-4655(86)90109-8}{Representations for vacuum potentials in stellarators},
Comput. Phys. Commun. \textbf{40} (1986), 203--218.
\bibitem{elp}
A.~Enciso, A.~Luque and D.~Peralta-Salas,
\href{https://doi.org/10.4171/JEMS/1410}{MHD equilibria with nonconstant pressure in nondegenerate toroidal domains},
J. Eur. Math. Soc. \textbf{27} (2025), 2251--2291.
\bibitem{fitz}
R.~Fitzpatrick, \href{https://farside.ph.utexas.edu/teaching/plasma1/Fusionhtml/node26.html}{Classical closure scheme}, University of Texas at Austin, online lecture notes.
\bibitem{gb0}
D.~A. Garren and A.~H. Boozer, \href{https://doi.org/10.1063/1.859915}{Magnetic field strength of toroidal plasma equilibria}, Phys. Fluids B \textbf{3} (1991), 2805--2821.
\bibitem{gb}
D.~A. Garren and A.~H. Boozer, \href{https://doi.org/10.1063/1.859916}{Existence of quasihelically symmetric stellarators}, Phys. Fluids B \textbf{3} (1991), 2822--2834.
\bibitem{gerner}
W.~Gerner, \href{https://doi.org/10.1137/23M1615693}{Properties of the Biot--Savart operator acting on surface currents},
SIAM J. Math. Anal. \textbf{56} (2024), 6446--6482.
\bibitem{windings}
W.~Gerner, \href{https://arxiv.org/abs/2408.00492}{Asymptotic windings, surface helicity and their applications in plasma physics},
arXiv:2408.00492 (2024).
\bibitem{hall}
L.~S. Hall and B.~McNamara,
\href{https://doi.org/10.1063/1.861189}{Three-dimensional equilibrium of the anisotropic, finite-pressure guiding-center plasma: Theory of the magnetic plasma},
Phys. Fluids \textbf{18} (1975), 552--565.
\bibitem{helander}
P.~Helander, \href{https://doi.org/10.1088/0034-4885/77/8/087001}{Theory of plasma confinement in non-axisymmetric magnetic fields}, Rep. Prog. Phys. \textbf{77} (2014), 087001.
\bibitem{hudson}
S.~R. Hudson, D.~A. Monticello and A.~H. Reiman,
\href{https://doi.org/10.1063/1.1377614}{Reduction of islands in full-pressure stellarator equilibria},
Phys. Plasmas \textbf{8} (2001), 3377.
\bibitem{forces}
S.~Hurwitz, M.~Landreman and A.~Kaptanoglu,
\href{https://arxiv.org/abs/2410.09337}{Electromagnetic coil optimization for reduced Lorentz forces},
arXiv:2410.09337 (2024).
\bibitem{ipw}
L.-M. Imbert-G\'erard, E.~J. Paul and A.~M. Wright,
\href{https://doi.org/10.1137/1.9781611978223}{\emph{An Introduction to Stellarators: From Magnetic Fields to Symmetries and Optimization}},
SIAM, Philadelphia, 2024.
\bibitem{jacobson}
T.~Jacobson, \href{https://doi.org/10.1017/S0022377825000133}{Guiding-centre Lagrangian and quasi-symmetry},
J. Plasma Phys. \textbf{91} (2025), E46.
\bibitem{jakubowski}
M.~Jakubowski et al.,
\href{https://doi.org/10.1088/1741-4326/ac1b68}{Overview of the results from divertor experiments with attached and detached plasmas at Wendelstein 7-X and their implications for steady-state operation},
Nucl. Fusion \textbf{61} (2021), 106003.
\bibitem{jsl}
R.~Jorge, W.~Sengupta and M.~Landreman, \href{https://doi.org/10.1088/1741-4326/ab90ca}{Construction of quasisymmetric
stellarators using a direct coordinate approach},
Nucl. Fusion \textbf{60} (2020), 076021.
\bibitem{kw}
G.~Katz and J.~Weeks,
\href{https://doi.org/10.1103/PhysRevD.70.063527}{Polynomial interpretation of multipole vectors},
Phys. Rev. D \textbf{70} (2004), 063527.
\bibitem{bootstrap}
M.~Landreman, S.~Buller and M.~Drevlak,
\href{https://doi.org/10.1063/5.0098166}{Optimization of quasi-symmetric stellarators with self-consistent bootstrap current and energetic particle confinement},
Phys. Plasmas \textbf{29} (2022), 082501.
\bibitem{lp}
M.~Landreman and E.~Paul,
\href{https://doi.org/10.1103/PhysRevLett.128.035001}{Magnetic fields with precise quasisymmetry
for plasma confinement}, Phys. Rev. Lett. \textbf{128} (2022), 035001.
\bibitem{ls}
M.~Landreman and W.~Sengupta,
\href{https://doi.org/10.1017/S0022377819000783}{Constructing stellarators with quasisymmetry to high order},
J. Plasma Phys. \textbf{85} (2019), 815850601.
\bibitem{littlejohn}
R.~G. Littlejohn, \href{https://doi.org/10.1017/S002237780000060X}{Variational principles of guiding centre motion},
J. Plasma Phys. \textbf{29} (1983), 111--125.
\bibitem{lopez}
O.~E. L\'opez,
\href{https://arxiv.org/abs/2610.29921}{Exact nonsymmetric vacuum magnetic field with nested toroidal flux surfaces and nonzero rotational transform},
arXiv:2610.29921 (2026).
\bibitem{mathlib}
The mathlib Community, \href{https://doi.org/10.1145/3372885.3373824}{The Lean mathematical library},
in \emph{Proceedings of the 9th ACM SIGPLAN International Conference
on Certified Programs and Proofs} (CPP 2020), 2020, 367--381.
\bibitem{lean}
L.~de Moura and S.~Ullrich, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction --- CADE 28}, Lecture Notes
in Computer Science 12699, Springer, 2021, 625--635.
\bibitem{nemov}
V.~V. Nemov, S.~V. Kasilov, W.~Kernbichler and M.~F. Heyn,
\href{https://doi.org/10.1063/1.873749}{Evaluation of $1/\nu$ neoclassical transport in stellarators},
Phys. Plasmas \textbf{6} (1999), 4622--4632.
\bibitem{nz}
J.~N\"uhrenberg and R.~Zille,
\href{https://doi.org/10.1016/0375-9601(88)90080-1}{Quasi-helically symmetric toroidal stellarators},
Phys. Lett. A \textbf{129} (1988), 113--117.
\bibitem{perrella}
D.~Perrella, \href{https://doi.org/10.1016/j.physd.2025.134762}{Closed orbits of MHD equilibria with orientation-reversing symmetry},
Physica D \textbf{481} (2025), 134762.
See also \href{https://arxiv.org/abs/2411.04504}{arXiv:2411.04504}, Proposition~1.1 and Lemma~2.3.
\bibitem{pps}
D.~Perrella, D.~Pfefferl\'e and L.~Stoyanov,
\href{https://doi.org/10.1007/s42985-022-00182-3}{Rectifiability of divergence-free fields along invariant $2$-tori},
Partial Differ. Equ. Appl. \textbf{3} (2022), 50.
\bibitem{plasma}
\Proj{} contributors, \href{https://github.com/siddhartha-gadgil/PlasmaLean}{\Proj{}},
Lean and AI-assisted mathematics towards stellarator design, 2026, tag \nom{exterior-rigidity-paper} (commit \nom{a8cd1bb2}).
\href{https://siddhartha-gadgil.github.io/PlasmaLean/}{Project documentation}
and \href{https://github.com/siddhartha-gadgil/PlasmaLean/blob/exterior-rigidity-paper/notes/theory/period-rigidity-assessment.md}{notes on exterior rigidity}.
\bibitem{contracts}
\Proj{} contributors, \href{https://siddhartha-gadgil.github.io/PlasmaLean/model-contracts.html}{Model contracts},
C1--C5, accessed 14 December 2026.
\bibitem{ph}
G.~G. Plunk and P.~Helander,
\href{https://doi.org/10.1017/S0022377818000259}{Quasi-axisymmetric magnetic fields: weakly
non-axisymmetric case in a vacuum}, J. Plasma Phys. \textbf{84}
(2018), 905840205.
\bibitem{pppl}
Princeton Plasma Physics Laboratory,
\href{https://www.pppl.gov/about/history}{History of the Laboratory},
Project Matterhorn, 1951.
\bibitem{rhb}
E.~Rodr\'iguez, P.~Helander and A.~Bhattacharjee, \href{https://doi.org/10.1063/5.0008551}{Necessary and sufficient conditions for quasisymmetry}, Phys. Plasmas \textbf{27}
(2020), 062501.
\bibitem{measures}
E.~Rodr\'iguez, E.~J. Paul and A.~Bhattacharjee,
\href{https://doi.org/10.1017/S0022377821001331}{Measures of quasisymmetry for stellarators},
J. Plasma Phys. \textbf{88} (2022), 905880109.
\bibitem{rsb}
E.~Rodr\'iguez, W.~Sengupta and A.~Bhattacharjee,
\href{https://doi.org/10.1063/5.0060115}{Generalized Boozer coordinates: A natural coordinate system for quasisymmetry},
Phys. Plasmas \textbf{28} (2021), 092510.
\bibitem{roussel}
R.~Roussel,
\href{https://doi.org/10.1007/s12220-024-01849-6}{Shape differentiation for Poincar\'e maps of harmonic fields in toroidal domains},
J. Geom. Anal. \textbf{35} (2025), 19.
\bibitem{qi}
E.~S\'anchez, J.~L. Velasco, I.~Calvo, J.~M. Garc\'ia-Rega\~na, C.~Salcuni and J.~A. Alonso,
\href{https://doi.org/10.1088/1741-4326/ae54ad}{CIEMAT-QI4X: a reactor-relevant quasi-isodynamic stellarator configuration compatible with an island divertor},
Nucl. Fusion \textbf{66} (2026), 056008.
\bibitem{seng}
W.~Sengupta, A.~Bhattacharjee, T.~J. Klotz, A.~O. Brown, J.~W. Burby,
V.~N. Duarte, S.~Patil and S.~Buller,
\href{https://arxiv.org/abs/2610.28466}{Exact nonsymmetric vacuum magnetic fields with nested toroidal surfaces},
arXiv:2610.28466 (2026).
\bibitem{kdv}
W.~Sengupta, N.~Nikulsin, S.~Buller, R.~Madan, E.~J. Paul, R.~Nies,
A.~A. Kaptanoglu, S.~R. Hudson and A.~Bhattacharjee,
\href{https://doi.org/10.1063/5.0341763}{Periodic Korteweg--de Vries potentials generate quasisymmetric magnetic fields},
Phys. Plasmas \textbf{33} (2026), 092510.
\bibitem{surface}
W.~Sengupta, E.~J. Paul, H.~Weitzner and A.~Bhattacharjee,
\href{https://doi.org/10.1017/S0022377821000039}{Vacuum magnetic fields with exact quasisymmetry near a flux surface. Part 1. Solutions near an axisymmetric surface},
J. Plasma Phys. \textbf{87} (2021), 905870205.
\bibitem{spitzer}
L.~Spitzer, Jr., \href{https://doi.org/10.1063/1.1705883}{The stellarator concept}, Phys. Fluids \textbf{1}
(1958), 253--264.
\bibitem{tau}
TauCeti contributors, \href{https://github.com/TauCetiProject/TauCeti}{TauCeti},
Lean library.
\bibitem{coils}
F.~Wechsung, M.~Landreman, A.~Giuliani, A.~Cerfon and G.~Stadler,
\href{https://doi.org/10.1073/pnas.2202084119}{Precise stellarator quasi-symmetry can be achieved with
electromagnetic coils}, Proc. Natl. Acad. Sci. USA \textbf{119}
(2022), e2202084119.
\bibitem{ws}
H.~Weitzner and W.~Sengupta,
\href{https://doi.org/10.1063/1.5139315}{Exact non-symmetric closed line vacuum magnetic fields in a topological torus},
Phys. Plasmas \textbf{27} (2020), 022110.
\bibitem{wiedman}
A.~Wiedman, S.~Buller and M.~Landreman,
\href{https://doi.org/10.1017/S0022377824000540}{Coil optimization for quasi-helically symmetric stellarator configurations},
J. Plasma Phys. \textbf{90} (2024), 905900307.
\bibitem{lawson}
S.~E. Wurzel and S.~C. Hsu,
\href{https://doi.org/10.1063/5.0083990}{Progress toward fusion energy breakeven and gain as measured against the Lawson criterion},
Phys. Plasmas \textbf{29} (2022), 062103.
\bibitem{zhang}
G.~Zhang, Exactly quasisymmetric magnetohydrostatic equilibria are
axisymmetric, \href{https://arxiv.org/abs/2612.23286}{arXiv:2612.23286} (2026).
\end{thebibliography}
\end{document}